\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.19in,top=.98in,bottom=1in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{23,68,99}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Dylan Souvage},
 pdftitle={Length bounds for permutation-invariant quantum codes}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\e}{\mathrm e}

\newcommand{\atanh}{\operatorname{arctanh}}

\newcommand{\sincG}{\mathcal B}

\newcommand{\dist}{\operatorname{dist}}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Length bounds for permutation-invariant\\[4pt]quantum codes\par}
\vspace{12pt}
{\large Dylan Souvage\par}
\vspace{4pt}
{\small School of Information, University of California, Berkeley\\
\href{mailto:dsouvage@berkeley.edu}{\texttt{dsouvage@berkeley.edu}}\par}
\vspace{5pt}
{\small January 2027}
\end{center}
\begin{abstract}
How many physical qubits does a permutation-invariant code need to protect one qubit against $t$ arbitrary errors?
We obtain a length below $3.64666\,t^2$ for all sufficiently large $t$.
For codewords with alternating binomial probabilities on equally spaced Dicke states, we determine the optimal leading coefficient to be approximately $3.64678392835$, and identify the term of order $t\log t$. We show how much can be saved by admitting extra sites and arbitrary amplitudes on the two alternating supports.
The proof converts phase cancellation into nonnegative polynomial interpolation. A construction and an obstruction have the same limiting logarithmic potential. A polynomial change to the probabilities improves on the threshold for that family.
For the lower bound we combine a degree-$21$ spin certificate with positivity of two projector expectations and a gap in the finite spectrum. We obtain $362759873\,n\ge 200000000\,D(D+1)+139319111$ at every detection distance $D\ge2$, with equality exactly at $(n,D)=(7,3)$. The limiting coefficient for error correction lies within $9.32\cdot10^{-10}$ of a ceiling for this Laguerre method. The unrestricted asymptotic optimum remains open.
\end{abstract}
\section{The length problem}
A code in $H_n=\operatorname{Sym}^n(\C^2)$ is insensitive to permutations of the physical qubits. We ask how short such a code can be if it must also correct arbitrary errors on $t$ unknown sites. Write $N(t)$ for the least $n$ admitting a rank-two orthogonal projector $P$ with range in $H_n$ such that
\begin{equation}\label{eq:KL}
 P E P = c_E P
 \quad\text{for every Pauli product of weight at most } 2t .
\end{equation}
By linearity this includes every operator supported on at most $2t$ sites. These are the Knill--Laflamme conditions~\cite{kl}. A detection distance of at least $D$ means the same condition for all weights strictly below $D$. We allow complex amplitudes and either parity of $n$.

\begin{theorem}\label{th:global}
For the unrestricted length problem,
\[
 \frac{800000000}{362759873}
 <\liminf_{t\to\infty}\frac{N(t)}{t^2}
 \le \limsup_{t\to\infty}\frac{N(t)}{t^2}
 \le\frac{1984402959}{544170050}.
\]
The endpoints are approximately $2.205315581$ and $3.646659641$.
At every integer detection distance $D\ge 2$, a code as above has
\begin{equation}\label{eq:finite}
 362759873\,n\ge200000000\,D(D+1)+139319111.
\end{equation}
Equality holds exactly when $(n,D)=(7,3)$. Thus the additive constant is optimal at this particular slope.
\end{theorem}

The upper bound comes from a question about the phases of a familiar class of codes. Let $|w\rangle_n$ be the normalized sum of all computational basis vectors of weight $w$. For a positive integer spacing $d$, put $M=2t+1$, $n=Md$, and consider the pair
\begin{equation}\label{eq:alternating}
 |\psi_b\rangle=2^{-(M-1)/2}
 \sum_{\substack{0\le i\le M\\ i\equiv b\pmod 2}}
 \binom Mi^{1/2} \e^{\ii\theta_i}|di\rangle_n,\qquad b=0,1 .
\end{equation}
Write $N_{\alt}(t)$ for the least such length satisfying~\eqref{eq:KL}, allowing all choices of $d$ and the phases. The definition fixes both the number of intervals and the probabilities.

\begin{theorem}\label{th:alt}
The equation in Lemma~\ref{le:root} specifies a unique $c_*$ in the indicated interval. Then
\[
 N_{\alt}(t)=(4-2c_*)t^2+O(t\log t),\qquad
 3.64678392834<4-2c_*<3.64678392836 .
\]
\end{theorem}

The separation between the two upper coefficients is small, but it answers a structural question. Optimizing all phases of~\eqref{eq:alternating} cannot achieve the upper bound in Theorem~\ref{th:global}. We add a small positive fraction of extra intervals and multiply the probabilities by a positive polynomial. Its degree fits the extra freedom in the diagonal error conditions. Its zeros control the complex integral that enforces the off-diagonal conditions. Both upper bounds are asymptotic existence statements. They give no practical starting value of $t$.

How many extra sites are needed for a smaller leading coefficient? On the grid $0,d,\ldots,(2(t+s)+1)d=n$, let $N^{[s]}(t)$ denote the least length for arbitrary amplitudes on the even and odd index sets, respectively. In Appendix~\ref{sec:companion} we show that $N^{[0]}=N_{\alt}$ and, for the positive constant $\eta$ in~\eqref{eq:app-eta},
\begin{align*}
 N_{\alt}(t)&=(4-2c_*)t^2-\eta^{-1}t\log t+O(t),\\
 N_{\alt}(t)-N^{[s]}(t)&=(3/\eta)\,ts\log(t/s)+O(ts)
 \qquad (1\le s\le\epsilon_0t)
\end{align*}
for some fixed $\epsilon_0>0$. Hence $s=o(t)$ preserves the leading coefficient, even when we allow zero amplitudes. For $s=\lfloor\epsilon t\rfloor$ and every sufficiently small fixed $\epsilon>0$, even the limsup is strictly smaller.

\paragraph{Previous work.}
Ouyang's spaced Dicke-state construction~\cite{ouyang} and the family of Aydin, Alekseyev and Barg~\cite{aab} give leading coefficient four. In an earlier finite study~\cite{finitecodes}, we considered errors of weights five through twelve. Li~\cite{li} obtained an upper coefficient $98/25$ by choosing phases in~\eqref{eq:alternating}, with an explicit length valid for $t\ge75$. We use Li's reduction to two independent sets of moment equations. We turn these equations into polynomial interpolation and give complementary existence and impossibility proofs. The upper estimate in Theorem~\ref{th:global} reduces the coefficient $98/25$ by about $6.97\%$.

On the lower side see Zhang and Chen~\cite{zc} and Barg~\cite{barg} for quadratic length bounds. Xiang~\cite{xiang} developed a two-copy calculation giving $20n>11D(D+1)$ and related its limiting form to the planar lattice constant. Qian~\cite{qian} proved strict improvement within a hierarchy of Laguerre polynomial tests and obtained a coefficient strictly greater than $240/109$. The public review of that result reports a degree-$13$ certificate giving $40000/18139$. We give a degree-$21$ witness, a sharp intercept at the stated slope and a Poisson summation obstruction for the limiting polynomial tests. The latter bounds the power of a method and leaves the upper bound for actual codes untouched.

\paragraph{Organization.}
Section~\ref{sec:spin} proves the lower bounds independently of the constructions. Section~\ref{sec:interp} gives the interpolation criterion. Section~\ref{sec:profile} constructs a probability law that places the interpolation nodes. Section~\ref{sec:contour} uses the same law for a polynomial interpolant and a linear obstruction, proving Theorem~\ref{th:alt}. Section~\ref{sec:weights} changes the probabilities to finish Theorem~\ref{th:global}. Section~\ref{sec:checks} describes the exact arithmetic and formal checks. The value requested in Physics Commons problem PC-91651~\cite{pc} remains undetermined.

\section{A finite-spin lower bound}\label{sec:spin}
We give the normalization of the two-copy test explicitly. It matters here because the polynomials must have the required signs at finite $n$ as well as in the limit. The transfer follows Xiang~\cite{xiang} and Qian~\cite{qian}.

\subsection{The sign test}
The conjugation action of $\mathrm{SU}(2)$ on $\operatorname{End}(H_n)$ contains one copy of each spin $\ell=0,\ldots,n$ by the Clebsch--Gordan decomposition. Choose a Hilbert--Schmidt orthonormal Hermitian basis $F_{\ell k}$ in each summand. Put
\[
 A_\ell=\sum_k|\tr(PF_{\ell k})|^2,\qquad
 B_\ell=\sum_k\tr(PF_{\ell k}PF_{\ell k}),\qquad
 u_\ell=2\ell(\ell+1)/n .
\]
The difference $B_\ell-A_\ell/2$ is a sum of squared norms of traceless parts on the two-dimensional code. It vanishes when $\ell<D$. Indeed, rotations of the highest weight vector $J_+^\ell$ span the summand and each is a linear combination of terms of weight at most $\ell$. Here $J_i$ are the spin generators on $H_n$ with $\sum_i J_i^2=n(n+2)I/4$.

For $0\le j\le n$ let $E_j$ be the projector onto total spin $n-j$ in $H_n^{\otimes2}$ divided by its rank $r_j=2(n-j)+1$. The swap acts by $(-1)^j$. For example, a highest weight vector in the binary form realization contains the $j$th power of the alternating determinant times equal powers of the first coordinates. Define the Casimir on the second leg by
\[
 \mathcal L X=\tfrac12 n(n+2)X-2\sum_i (I\otimes J_i)X(I\otimes J_i).
\]
Its eigenvalue on second-leg spin $\ell$ is $\ell(\ell+1)$. Each $I\otimes J_i$ is a component of a vector operator and thus connects only total spins differing by at most one. Within a fixed total spin its compression equals half the total generator by swap symmetry. In particular
\[
 \mathcal L E_j=\alpha_j E_{j-1}+\beta_j E_j+\gamma_j E_{j+1},\qquad
 \beta_j=\tfrac12\big((2j+1)n-j(j-1)\big).
\]
Out-of-range terms are zero. Trace zero and self-adjointness for $\|E_j\|^2=1/r_j$ give $\gamma_j=-\beta_j-\alpha_j$ and $\alpha_{j+1}=\gamma_j r_j/r_{j+1}$, starting at $\alpha_0=0$. Thus
\[
 \alpha_j=-\frac{a_j}{2r_j},\quad \gamma_j=-\frac{g_j}{2r_j},\quad
 a_j=j(n-j+1)(2n-j+2),\quad g_j=(j+1)(n-j)(2n-j+1).
\]
The recurrence $E_j=R_{j,n}(2\mathcal L/n)E_0$ follows, with $R_{-1,n}=0$, $R_{0,n}=1$ and, suppressing the second index,
\begin{equation}\label{eq:spinrec}
 g_j R_{j+1}=g_j R_j+a_j(R_j-R_{j-1})-n r_j u R_j,\qquad 0\le j<n .
\end{equation}

Averaging the tensor squares of pure spin-coherent projectors over rotations gives $E_0$ by irreducibility. Expanding a coherent projector in the Hermitian basis and averaging its real coefficient products gives
$E_0=\sum_{\ell,k}w_\ell F_{\ell k}\otimes F_{\ell k}$
by orthogonality, with $w_\ell>0$. For strict positivity, the coherent projectors span the Hermitian matrices. An operator orthogonal to them gives a zero polynomial in $z,\bar z$ upon testing $(|0\rangle+z|1\rangle)^{\otimes n}$. Each coefficient recovers a matrix entry up to a nonzero binomial factor.

For a real vector $c=(c_0,\ldots,c_b)$ with $b\le n$ put
\[
 p_n(u)=\sum_{j=0}^b c_j R_{j,n}(u),\qquad
 q_n(u)=\sum_{j=0}^b (1-2(-1)^j)c_j R_{j,n}(u).
\]
The trace of $E_j$ against $P\otimes P$ gives the weighted $A_\ell$ sum with polynomial $R_{j,n}$. Inserting the swap replaces $A_\ell$ by $B_\ell$ and multiplies that trace by $(-1)^j$. Subtracting half the first identity from the second and summing yields
\begin{equation}\label{eq:spin}
 \sum_{\ell=0}^n w_\ell p_n(u_\ell)(B_\ell-A_\ell/2)
 =-\tfrac12\sum_{\ell=0}^n w_\ell q_n(u_\ell)A_\ell .
\end{equation}
The right side permits a useful relaxation. For any $s_j\ge0$ put
\[
 \bar q_n=q_n-\sum_{j=0}^b s_j R_{j,n}.
\]
In fact $\sum_\ell w_\ell A_\ell R_{j,n}(u_\ell)=\tr(E_j(P\otimes P))\ge0$ by positivity of both operators. Thus replacing $q_n$ by $\bar q_n$ gives an \emph{upper} bound on the right side of~\eqref{eq:spin}. If $\bar q_n(u_\ell)>0$ for every $\ell$, that upper bound is negative since $A_0>0$. It follows that $p_n(u_\ell)<0$ at some $\ell\ge D$. We shall use this test directly on the spectrum.

\subsection{The line through the seven-qubit code}
Write
\[
 \Delta=\frac{362759873}{10^8},\qquad h=7\Delta-24=\frac{139319111}{10^8}.
\]
We will prove $n\Delta\ge2D(D+1)+h$ and determine the equality case. The three integer vectors below specify the degree-$21$ tests. In the first test the coefficients are $c$. In the second they depend affinely on $n$ via $X,Y$.
\begin{center}
\small
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrrr@{}}
\toprule
$j$ & $c_j$ & $X_j$ & $Y_j$\\
\midrule
0 & $-1000000000000000$ & $-100000000000000000$ & $-100000000000000000$ \\
1 & $-356619068218926$ & $-36066418834352190$ & $-36070554443813950$ \\
2 & $-25213167723780$ & $-2874287345253015$ & $-2879956596314864$ \\
3 & $25943170186305$ & $2599758824459825$ & $2601632056987148$ \\
4 & $6695229353762$ & $928154439674260$ & $930230888012038$ \\
5 & $-9751660560464$ & $-534710645711702$ & $-532396062363137$ \\
6 & $-8199917246027$ & $-403260921769941$ & $-402568354028662$ \\
7 & $-2070899348175$ & $116951109121675$ & $116572933576700$ \\
8 & $599384765323$ & $294585228805994$ & $294437214057853$ \\
9 & $545360819989$ & $201860473938520$ & $202203541484498$ \\
10 & $58605320531$ & $75746719925362$ & $76174842130584$ \\
11 & $-83259832267$ & $11143731156582$ & $11348950288944$ \\
12 & $-33408077354$ & $-4608615341975$ & $-4611666557071$ \\
13 & $7620370844$ & $-3131614991139$ & $-3197606671644$ \\
14 & $8405906713$ & $-269706662036$ & $-299407493647$ \\
15 & $390406296$ & $809471524602$ & $826807967552$ \\
16 & $-1597316747$ & $792953644300$ & $825212838071$ \\
17 & $-511150830$ & $447197374781$ & $468173532926$ \\
18 & $90210790$ & $156226659366$ & $163157813634$ \\
19 & $70470584$ & $25347082106$ & $26089226081$ \\
20 & $1899410$ & $-2488990639$ & $-2689341602$ \\
21 & $-4100894$ & $-1438535347$ & $-1522662539$ \\
\bottomrule
\end{tabular}
\end{center}
\paragraph{A preliminary bound.}
For $n\ge21$ the pair from $c$ satisfies $p_n>0$ on $[\Delta,\infty)$ and $q_n>0$ on $[0,\infty)$. For $n\ge7$ the same signs hold with $\Delta$ replaced by $3.63$ for the vector
\[
 (-1000000,-355928,-26385,25508,8288,-9388,-7546,-2019).
\]
The exact sign checks appear below. Also, $n\ge D$, since otherwise even all matrix units would compress to scalars. The degree-one pair $p_n=u-4$, $q_n=3u$ gives $D(D+1)<2n$. Indeed some $A_\ell$ with $\ell>0$ is positive since the rank-two projector is nonscalar on the space of dimension $n+1>2$. For $n<21$ we get $2\le D\le5$. For $D=2,3,4,5$, degree one and, when available, degree seven give respectively $n\ge4,7,12,17$. Together these prove
\begin{equation}\label{eq:pre}
 2D(D+1)<n\Delta
\end{equation}
at every length.

\paragraph{Short lengths.}
Assume $n\Delta\le 2D(D+1)+h$. By~\eqref{eq:pre} and $0<h<\Delta$ the only candidate for a given $D$ is
$n=\lfloor(2D(D+1)+h)/\Delta\rfloor$.
When $n<2400$ the degree-one bound gives $D<70$. Omitting $(n,D)=(7,3)$, exactly 31 pairs survive. The file \texttt{anc/short.json} gives an integer vector for each pair. On all $26{,}505$ spectral points combined, direct substitution gives $q_n(u_\ell)>0$ and, when $\ell\ge D$, also $p_n(u_\ell)>0$. This excludes the 31 pairs. For example the bound gives $n\ge41$ at $D=8$ and $n\ge51$ at $D=9$.

Equality is attained by the seven-qubit code in Example~4 of Aydin, Alekseyev and Barg~\cite{aab}. Its two unnormalized vectors of squared norm $30$ are
\[
 3|0^7\rangle+\sum_{|x|=5}|x\rangle,\qquad
 \sum_{|x|=2}|x\rangle-3|1^7\rangle .
\]
Direct compression of all $211$ Pauli products of weight at most two gives scalars. Flipping the first three bits gives a normalized off-diagonal entry $1/5$. In particular $D=3$ and no larger intercept is possible at this slope.

\paragraph{Large lengths.}
Suppose $n\ge2400$ and again $n\Delta\le2D(D+1)+h$. By~\eqref{eq:pre} we have
$\Delta-h/n\le u_D<\Delta$. There is a gap in the spectrum around $4\Delta$:
\begin{equation}\label{eq:gap}
 n(u_\ell-4\Delta)^2>28\qquad(0\le\ell\le n).
\end{equation}
Indeed $125n<69D(D+1)$ by the assumed upper bound on $n\Delta$ and $n\ge2400$, so $D\ge66$. The integer $m=2\ell(\ell+1)-8D(D+1)-2$ has $|m|\ge4D+2$, as seen by splitting at $\ell=2D$. On the other hand
\[
 |n(u_\ell-4\Delta)-m|=|2+4n(u_D-\Delta)|<4.
\]
Now $(4D-2)^2>28\cdot69D(D+1)/125>28n$ gives~\eqref{eq:gap}.

Take the coefficient vector $(n-2400)X+2400Y$ for $p_n,q_n$ and the nonnegative vector $(n-2400)S+2400T$ for $s$. Its only nonzero coordinates come from
\[
 \begin{array}{c|rr}
 j&S_j&T_j\\ \hline
 9&960569976467038&963671722009234\\
 17&2624395656210&2722382941432
 \end{array}
\]
Set $a=4\Delta-1/8$, $b'=4\Delta+1/8$ and $\lambda=91972946992846320$.
The signs we certify are
\begin{equation}\label{eq:signs}
\begin{aligned}
 p_n(u-h/n)&>0 &&(u\ge\Delta),\\
 \bar q_n(u)&>0 &&(0\le u\le a\ \text{or}\ u\ge b'),\\
 \bar q_n(u)-\lambda\big[n(u-4\Delta)^2-28\big]&>0 &&(a\le u\le b').
\end{aligned}
\end{equation}
The first sign covers $u_\ell$ for $\ell\ge D$ after shifting. The other two imply $\bar q_n(u_\ell)>0$ for all $\ell$ by~\eqref{eq:gap}. This contradicts~\eqref{eq:spin}. It proves the strict bound for $n\ge2400$ and completes the equality analysis.

\paragraph{Exact sign checks.}
For a degree-$b$ test multiply by $G=\prod_{j=0}^{b-1}g_j>0$ in~\eqref{eq:spinrec}. Each monomial $n^i u^j$ then has $i\ge j$ because each $u$ enters with a factor of $n$. The shift in~\eqref{eq:signs} preserves polynomiality. Clear constant denominators and write $n=n_0+y$, with $n_0=b$ for the preliminary tests or $2400$ for~\eqref{eq:signs}. The degrees in $y,u$ are bounded by $2b,b$ for the former and $2b+1,b$ for the latter. We check each coefficient of $y^i$ separately as a polynomial in $u$. This proves the signs for all real $y\ge0$. For a bounded interval $[l,r]$, replace $u$ by $(l+rz)/(1+z)$ and multiply by $(1+z)^b$. The leading coefficient checks the endpoint at infinity.

For a polynomial $f=\sum f_j u^j$ of degree $k>0$ on the half-line starting at $A/B$, put $u=A/B+2kz/(1-z)$. The degree-$k$ Bernstein coefficients of $(1-z)^k f(u)$ on $[0,1]$, scaled by $k!\,B^k$, are
\[
 i!(k-i)!(2kB)^i\sum_{j=i}^k\binom ji f_j A^{j-i} B^{k-j}.
\]
Bisect undecided intervals by de Casteljau addition, clearing powers of two. At every leaf all coefficients are nonnegative and both endpoints positive. A second check uses Sturm variations and positivity at the left endpoint. The table gives the exact counts from \texttt{anc/finite.py} and \texttt{anc/sharp.py}.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Test & Polynomials & Terminal intervals & Maximum depth\\
\midrule
Degree 7, $p_n$ &15&83&5\\
Degree 7, $q_n$ &15&66&7\\
Degree 21, $p_n$ from $c$ &43&404&18\\
Degree 21, $q_n$ from $c$ &43&307&18\\
\midrule
Shifted $p_n$ &44&1622&18\\
$\bar q_n$ on $[0,a]$ &44&44&0\\
Last expression in~\eqref{eq:signs} on $[a,b']$ &44&357&10\\
$\bar q_n$ on $[b',\infty)$ &44&1110&16\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Why a sign test on the spectrum alone can fail}
The projector inequalities used above genuinely enlarge the space of tests at low degree. To see this, take $n=106011$, $D=438$. The quantity $n-2D(D+1)/\Delta$ falls short of $h/\Delta$ by $2422508/362759873$. No test of degree at most 22 using only $p_n(u_\ell)\ge0$ for $\ell\ge D$, $q_n(u_\ell)\ge0$ for all $\ell$ and $q_n(0)>0$ can exclude this pair.

Indeed for the unmodified $q_n$, put
\[
\begin{aligned}
 I&=\{438,758,759,1025,1057,1159,1160,1315,1316,\\
 &\hspace{1.6em}1579,1582,1928,1947,2199,2261\},\\
 J&=\{876,877,1518,1519,1753,1755,2328,n\}.
\end{aligned}
\]
There are positive rational numbers $\alpha_i,\beta_j$ such that
\[
 q_n(0)+\sum_{i\in I}\alpha_i p_n(u_i)+\sum_{j\in J}\beta_j q_n(u_j)=0
\]
for every coefficient vector of length 23. To reproduce them, use each coordinate vector in turn, form the resulting square system, and solve by rational elimination. The file \texttt{anc/obstruction22.py} verifies all 23 signs and identities. This is an obstruction to the stated sign test alone. It implies no existence result for codes.

\subsection{The limiting test and its ceiling}
For fixed $j$, division of~\eqref{eq:spinrec} by $2n^2$ gives coefficientwise convergence to the ordinary Laguerre polynomial
$L_j(u)=\sum_{i=0}^j\binom ji(-u)^i/i!$.
Let $\mathcal T L_j=(-1)^jL_j$ and $p=\sum c_j L_j$ with the degree-$21$ vector $c$ alone. The limiting polynomials $p$ and $p-2\mathcal T p$ have positive leading coefficients and are strictly positive on $[\Delta,\infty)$ and $[0,\infty)$ respectively. For example, the same half-line check takes 55 and 44 terminal intervals and gives ten Sturm variations at each endpoint for each polynomial. This check is included in \texttt{anc/verify.py}.

Divide by $(1+u)^{21}$ and include the value at infinity. The strictly positive minima persist with the first endpoint decreased to some $\Delta'<\Delta$, and then for all sufficiently large $n$ by coefficientwise convergence. At $D=2t+1$, equation~\eqref{eq:spin} gives a lower limit at least $8/\Delta'>8/\Delta$. This proves the strict part of Theorem~\ref{th:global}.

\begin{proposition}\label{prop:ceiling}
If a nonzero polynomial $p$ satisfies $p\ge0$ on $[\delta,\infty)$ and $p-2\mathcal T p-\sum_j s_j L_j\ge0$ on $[0,\infty)$ with finitely many nonzero coefficients $s_j$ all nonnegative, then $\delta>2\pi/\sqrt3$.
\end{proposition}
\begin{proof}
On $\R^2$ set $f_p(x)=\e^{-\pi|x|^2}p(2\pi|x|^2)$. With Fourier kernel $\e^{-2\pi\ii x\cdot \xi}$ we have $\widehat f_p=f_{\mathcal T p}$. Indeed the transform replaces $z$ by $-z$ in the generating function
\[
 \sum_{j\ge0}z^j f_{L_j}(x)
 =(1-z)^{-1}\exp\bigl(-\pi |x|^2(1+z)/(1-z)\bigr)
\]
near $z=0$. Take a triangular lattice $\Lambda$ of covolume one, with shortest squared length $2/\sqrt3$. Its reciprocal is a rotation of $\Lambda$. Put $A=\sqrt2\Lambda$, $B=\Lambda/\sqrt2$. We have $A\subset B$, $A$ has covolume two, and $A^*$ is a rotation of $B$. Radiality and Poisson summation therefore give
\[
 \sum_{x\in A}f_{p-2\mathcal T p}(x)
 =\sum_{x\in A}f_p(x)-\sum_{x\in B}f_p(x)
 =-\sum_{x\in B\setminus A}f_p(x).
\]
For $\delta\le2\pi/\sqrt3$ the right side is strictly negative. Indeed $2\pi|x|^2\ge2\pi/\sqrt3$ on $B\setminus A$, and a nonzero polynomial cannot vanish at the infinitely many distinct squared lengths there. To see that the left side is nonnegative even with the extra projector terms, it remains to check
\begin{equation}\label{eq:latticepositive}
 \sum_{x\in A} f_{L_j}(x)\ge0 \quad(j\ge0).
\end{equation}

Here is a direct verification. For $z=(q,p')\in\R^2$ let
$W(z)\phi(u)=\exp(2\pi\ii p'(u-q/2))\phi(u-q)$ on $L^2(\R)$.
The operators $W(\sqrt2 x)$, $x\in A$, form a unitary representation of the additive group $A$. The phase in the product is the exponential of $\pi\ii$ times a signed determinant in $\sqrt2 A$, whose covolume is four. Define $\psi_j$ by
\[
 G_t(u)=2^{1/4}\exp(-\pi u^2+2\sqrt\pi\,tu-t^2/2)
       =\sum_{j\ge0}\psi_j(u)t^j/\sqrt{j!}.
\]
For real $s,t$, completing the square gives
\[
 \langle G_s,W(z)G_t\rangle
 =\exp\big(-\pi|z|^2/2+st+\sqrt\pi(q+\ii p')s+\sqrt\pi(-q+\ii p')t\big).
\]
Comparing the coefficient of $s^jt^j$ gives
$\langle\psi_j,W(z)\psi_j\rangle=\exp(-\pi|z|^2/2)L_j(\pi|z|^2)$.
For $F_k$ the lattice box of coordinates $-k,\ldots,k$ in a basis of $A$,
\[
 \frac{1}{|F_k|}\left\|\sum_{x\in F_k}W(\sqrt2 x)\psi_j\right\|^2
 =\sum_{x\in A}\frac{|F_k\cap(F_k-x)|}{|F_k|}f_{L_j}(x).
\]
Each ratio tends to one and is at most one. Absolute summability proves~\eqref{eq:latticepositive}, which supplies the contradiction.
\end{proof}
In particular this fixed-degree limiting sign method has ceiling $4\sqrt3/\pi$ in the error-correction normalization. Direct rational bounds on $\pi$ give
\[
 0<4\sqrt3/\pi-800000000/362759873<9.32\cdot 10^{-10}.
\]
We need no assertion that the ceiling is sharp, or that all two-copy or finite-length tests reduce to this particular limiting test.

\section{Replacing phases by a polynomial}\label{sec:interp}
\subsection{The adjacent moments}
We extend~\eqref{eq:alternating} by taking $T=t+s$, $M=2T+1$, $n=Md$ for integers $s\ge0$ and $d\ge1$. Give index $i$ probability proportional to $\binom Mi V_i$ on its parity, where $V_i$ is a polynomial in $i$ of degree at most $2s$, positive at all indices. Write $k=2t$. The order-$M$ alternating difference kills every polynomial of degree less than $M$, so the normalization sums agree. For $d>k$ the original probabilities already suffice. Below let $d\le k$ and put $L=k-d$.

It suffices to compare the two $k$-site marginals and require the cross marginal to vanish, since the states are symmetric. For two particular strings of weights $u,v$ the entry obtained from $|w\rangle_n\langle w'|$ vanishes unless $w-u=w'-v$. When these agree it is
\[
 \binom{n-k}{w-u}\bigg/\sqrt{\binom nw\binom n{w'}} ,
\]
with out-of-range binomials zero. If $d>t$, within a parity we must have $w=w'$. The remaining factor at $w=di$ is
$(w)_{\underline u}(n-w)_{\underline{k-u}}/(n)_{\underline k}$, where the underline denotes a falling factorial. Its product with $V_i$ has degree at most $k+2s=M-1$. The alternating difference therefore makes the two marginals equal.

In a cross marginal take $v-u=d$, so $w=di$ and $w'=w+d$. Split the numerator at $\binom{n-d}w$. Up to a common factor independent of $i$, the entry with both amplitudes included is
\[
 q_i A_i\sqrt{V_iV_{i+1}}\, w_{\underline u}(n-d-w)_{\underline{L-u}},
 \quad q_i=\e^{\ii(\theta_i-\theta_{i+1})},\quad
 A_i^2=\binom Mi\binom M{i+1}\binom{d(i+1)}d\binom{d(M-i)}d .
\]
Here $0\le u\le L$. This shift treats one parity of the lower endpoint $i$. The reverse shift, followed by conjugation, treats the other. They isolate adjacent edges even for $d\le t$. For $d>t$ these are all possible cross shifts. The displayed falling factorials span polynomials in $w$ of degree at most $L$ by triangular evaluation at $0,\ldots,L$ since $n-d\ge L$. Each edge phase can be fixed independently because the adjacent edges form a path.

Use centered edge coordinate $z=(i-T)/T$ and the entire function
\begin{equation}\label{eq:f}
 f(z)=\prod_{\nu\in\mathcal S}(1-T^2z^2/\nu^2),\quad
 \mathcal S=\{T+1,T+2,\ldots\}\sqcup\{T+2,T+3,\ldots\}
 \sqcup\{T+j/d:1\le j\le d\}.
\end{equation}
The product converges locally uniformly. At an integer $x=i-T$, $f(x/T)=A_i^2/A_T^2$. Indeed each infinite tail starting at $b+1$ telescopes to $b!^2/((b-x)!(b+x)!)$ there. The last $d$ factors give the two spacing binomials relative to their center. Write $G(z)=V_{T+Tz}V_{T+Tz+1}$ using polynomial evaluation, so $G=1$ in~\eqref{eq:alternating}. Both choices in the main text make $G$ even and positive on the real line.

On each centered parity $p=0,1$ take $N\in\{T,T-1\}$ of that parity and set
\[
 z_j=(-N+2j)/T,\quad 0\le j\le N,\quad
 E(z)=\prod_{j=0}^N(z-z_j),\quad \sincG(z)=\sin(\pi(Tz-p)/2).
\]
The centered parity may swap the labels of the two edge sets. The equations on each grid read
\begin{equation}\label{eq:mom}
 \sum_{j=0}^N q_{T+Tz_j}\sqrt{f(z_j)G(z_j)}\,A(z_j)=0
 \qquad(\deg A\le L).
\end{equation}
They are necessary for all $d\le k$ and sufficient when $d>t$. If $L\ge N$ the Vandermonde matrix rules them out. In particular $d\le t$ is impossible for $s=0$.

\subsection{An exact criterion}
Suppose $L<N$, write $D_0=N-L-1$, and define
\[
 H(z)=f(z)G(z)\frac{E(z)^2}{\sincG(z)^2},\qquad
 H(z_j)=\frac{4}{(\pi T)^2}f(z_j)G(z_j) E'(z_j)^2 .
\]
The expression at a lattice node is a removable value. The function $H$ is analytic near the real grid interval. Lemma~\ref{le:phase} requires only positive grid values. For the contour tests in the main text, we take $G$ even and positive on the entire real line, as in both applications. In particular $H$ is even in those tests. Appendix~\ref{sec:companion} handles nonsymmetric multipliers and possible zeros.

\begin{lemma}\label{le:phase}
Equation~\eqref{eq:mom} admits unit phases if and only if there is a real polynomial $P_0\ge0$ on $\R$, of degree at most $2D_0$, with $P_0(z_j)=H(z_j)$ at all nodes.
\end{lemma}
\begin{proof}
The kernel of the moment matrix consists of vectors $Q(z_j)/E'(z_j)$ with $\deg Q\le D_0$. Lagrange interpolation of $QA$ gives zero top coefficient because $\deg(QA)\le N-1$, and dimensions agree. Multiplying the vector on the left of~\eqref{eq:mom} by $2/(\pi T)$ thus gives the necessary polynomial $P_0=Q\overline Q$, where the bar conjugates coefficients. Conversely a nonnegative real polynomial factors this way by pairing conjugate roots and halving even real multiplicities. The phases are then
\[
 q_{T+Tz_j}=\frac{\pi T Q(z_j)}{2E'(z_j)\sqrt{f(z_j)G(z_j)}}.
\]
Both parity solutions lift together by $\theta_{i+1}=\theta_i-\arg q_i$.
\end{proof}

\subsection{Two complementary tests}\label{sec:tests}
For the construction, select $m_0$ positive grid nodes and their negatives. Write $S$ for the monic polynomial with those simple roots. Take $m_0=L+1$ or $L+2$ so that $N+1-m_0$ is odd. There are enough positive nodes in all applications below. Put
\[
 W=E^2/S,\qquad R=H/W=fG S/\sincG^2 .
\]
Interpolate $H$ at the roots of $W$, including its first derivative at every double root. The unique polynomial $P_0$ modulo $W$ of degree $<\deg W$ is even, hence has degree at most $2(N-m_0)\le2D_0$. We must prove its sign on the whole real line.

For an obstruction use only the centered even grid, with $N$ even and $E$ odd. Interlace $a_j=2j/T$ by $b_j=(2j-1)/T$ for $1\le j\le N/2$. Omit an odd number $m_0\le L$ of positive auxiliary sites, retaining the last one and omitting an even number between any consecutive retained sites. Reflect the retained set, and put
\[
 J(z)=\prod_{j\ {\rm retained}}(z^2-b_j^2),\quad
 U=EJ,\qquad R=H/U=fG E/(\sincG^2J).
\]
Here $U'(b_j)<0$ at every retained site. At the last one there is exactly one larger root, and consecutive retained sites have the same derivative sign by the even gaps. Reflection preserves the sign. Since $\deg U=2N+1-2m_0\ge2D_0+3$, the sum of the residues of $P_0/U$ must vanish. A necessary condition in Lemma~\ref{le:phase} is therefore
\begin{equation}\label{eq:dual}
 \sum_{j=0}^N H(z_j)/U'(z_j)
 =-\sum_{J(b)=0}P_0(b)/U'(b)\ \ge\ 0 .
\end{equation}
We will place the selected and omitted sites using one common rule. This makes the two versions of $R$ have the same exponential rate.

\section{A common profile for the two tests}\label{sec:profile}
We first specify the law used to round the site sets. The logarithms below will be the exponential rates of $|R|$ on the real and imaginary axes. All terminating decimals in estimates denote exact rationals.

\subsection{The two potentials}
For a random cutoff $B$ with support $[\ell,r]\subset(0,1)$, put $p_B(v)=\Pr(B\ge v)$ for $v\ge0$. A fraction $p_B(v)$ of nearby positive sites will be selected or omitted. For $0\le x<1$, $y>0$, set
\begin{align*}
 g(x)&=\tfrac12\big((1+x)\log(1+x)+(1-x)\log(1-x)\big),\\
 K(b,x)&=\tfrac12\big((b+x)\log(b+x)+(b-x)\log|b-x|\big)-b,\\
 I(b,y)&=\tfrac b2\log(b^2+y^2)-b+y\arctan(b/y),\\
 \Phi_c(x)&=-4g(x)+(2-c)\log(1-x^2)+\E K(B,x),\\
 \Psi_c(y)&=4y\arctan y-c\log(1+y^2)-\pi y+\E I(B,y).
\end{align*}
Here $0\log0=0$. The kernels $K,I$ equal half the integral of $\log|z-v|$ over $[-b,b]$ for $z=x,\ii y$ respectively. The expectation thus inserts the density $p_B(|v|)$ in these integrals. The subscript $c$ records the coefficient, with the law specified separately.

\begin{lemma}\label{le:flat}
For each $c$ in $\mathcal C=[.17641,.17713]$ there is a law with $\E B=2c$, $|B-2c|\le .004176$, for which $\Phi_c$ is constant on $[\ell,r]$ and strictly decreasing to the left and right of this interval. Its parameters below depend continuously on $c$.
\end{lemma}
\begin{proof}
Write $B=a+w u$, $u=\cos\theta$, with probability measure $\rho(\theta)\,\dd\theta/\pi$ on $[0,\pi]$. Use the complete box
\[
 .352\le a\le.355,\quad .003\le w\le.005,\quad
 \rho\in C[0,\pi],\quad \|\rho-1\|_\infty\le.12,\quad
 \int_0^\pi \rho(\theta)\,\dd\theta=\pi.
\]
Put $x=a+wv$ and expand $F(\cos\phi)=F_0+\sum_{k\ge1}F_k\cos(k\phi)$ where
\[
 D_c(x)=-8\atanh x-\frac{4(2-c)x}{1-x^2},\qquad
 F(v)=\E\log(x+B)+D_c(x).
\]
Consider the map
\begin{equation}\label{eq:map}
 a'=2c-w\E u,\qquad w'=2\exp F_0,\qquad
 \rho'(\theta)=1-\sum_{k\ge1}kF_k\cos(k\theta).
\end{equation}
At a fixed point the mean is $2c$. We first check that the map is a contraction.

For a power series $A(v)=\sum A_jv^j$ write $\|A\|_s=\sum|A_j|$. The norm is submultiplicative. The nonconstant cosine coefficients of $A(\cos\phi)$ satisfy $\sum k|A_k^{\cos}|\le \|\partial_v A\|_s$ because the expansion of $\cos^j\phi$ has nonnegative coefficients summing to one, supported through $j$. Use the geometric series bounds
$q=1/.69$, $b=1/.64$, $e=1/1.34$ for the reciprocals of $x+B,1-x,1+x$, respectively. Then
\[
 \|\partial_v F\|_s
 \le w\big[q+4(b+e)+2(1.824)(b^2+e^2)\big]<22w .
\]
Thus $\rho'$ is continuous, normalized and within $.11$ of one. The bound $|\E u|\le.12$ puts $a'$ in the box. As $.347\le x,B\le.36$,
\[
 \log(.0015)<\log(.694)+D_{.17641}(.36)
 \le F_0\le\log(.72)+D_{.17713}(.347)<\log(.0025),
\]
so $w'$ also lies in the box.

At fixed $c$ let $A,W_0,P$ denote absolute differences in $a,w,\rho$, using supremum norm for the last. The corresponding output differences satisfy
\begin{align*}
 A'&\le .12 W_0+.005P,\\
 W_0'&\le .005\big[24(A+W_0)+.008P\big],\\
 P'&\le .26 A+23W_0+.008P .
\end{align*}
Indeed the derivatives of $F$ in $a$ and $w$ have magnitude at most $22+q<24$. In the density difference subtract the logarithm at $u=0$ to get $wqP<.008P$ for $P>0$. For the last line differentiate $\partial_v F$ in series norm. The cost in $a$ is at most
$w[2q^2+4(b^2+e^2)+4(1.824)(b^3+e^3)]<.26$.
The cost in $w$ includes at most $22$ more from the prefactor, and the density contributes at most $wqP$. In the metric $\max(A,W_0,.02P)$ these bounds give a contraction factor below $1/2$. Uniform contraction and continuity in $c$ give a unique fixed point in the box, continuous in $c$.

To check flatness use
\[
 \log|\cos\phi-\cos\theta|
 =-\log2-2\sum_{k\ge1}\cos(k\phi)\cos(k\theta)/k .
\]
Integration against $\rho$ is justified by multiplying the summands by $v_0^k$ and letting $v_0\uparrow1$. The two logarithms arising from the cosine difference are bounded in magnitude by integrable functions since
$|1-v_0\e^{\ii z}|^2=(1-v_0)^2+4v_0\sin^2(z/2)$ for $1/2\le v_0<1$. This also covers the endpoints. At a fixed point, for $x=a+w\cos\phi$ the identity gives
\[
 \E\log|x-B|=\log(w/2)+\sum_{k\ge1}F_k\cos(k\phi)=F(\cos\phi).
\]
The distributional derivative of $\E K(B,x)$ is $\tfrac12\E(\log(x+B)-\log|x-B|)$ by local integrability. The last series gives continuity throughout the interval, with one-sided continuity from outside by domination by the endpoint logarithm. Thus the ordinary derivative $\Phi'_c$ vanishes on the closed interval $[a-w,a+w]$.

For $0<x<\ell=a-w$, the coefficient of $x^{2k}$ in $\Phi_c'(x)/x$ equals
\[
 \frac{\E B^{-2k-1}-4}{2k+1}-2(2-c).
\]
The constant is negative and the remaining coefficients are positive by $.347^{-1}<4$, $.36^{-3}>4+6(2-.17641)$ and $.36^{-2}>2$. The series increases to zero at $\ell$. For $x>r=a+w$ each term of the real derivative decreases, so it is again negative.

Finally $|\E u|=|F_1|/2\le11w$. Thus $|a-2c|\le11w^2$, giving $a\ge.352545$. Applying concavity of $\log$ and of $D_c$ to the uniform $\phi$ average gives
\[
 \log(w/2)\le\log(a+2c)+D_c(a)
 \le\log(.355+2\cdot.17713)+D_{.17713}(.352545)<\log(.002).
\]
This implies $w<.004$ and hence the claimed support estimate.
\end{proof}

\subsection{A threshold and a uniform gap}
For later use record the imaginary derivative
\begin{equation}\label{eq:psider}
 \Psi_c'(y)=4\arctan y+2(2-c)y/(1+y^2)-\pi+\E\arctan(B/y).
\end{equation}
For the laws in Lemma~\ref{le:flat} its zero $h$ on $[.28,.41]$ is in $(.320,.324)$, by substituting the extremes of $c$ and $.3486<B<.3585$. The second derivative exceeds two on the larger interval since $B/(B^2+y^2)\le1/(2y)$. We will always minimize on this larger interval.

\begin{lemma}\label{le:root}
Let $q_0=.1766080358245337$. In $\mathcal C$ there is a unique solution $c_*$ of
\begin{equation}\label{eq:zero}
 \Phi_c(a)=\min_{.28\le y\le.41}\Psi_c(y)
\end{equation}
using the fixed point at $c$. It satisfies $|c_*-q_0|<10^{-12}$.
\end{lemma}
\begin{proof}
We prove existence and the enclosure here. Uniqueness will follow from the matching bounds in Section~\ref{sec:contour}, which apply to any zero.

At a fixed height the difference $\Phi_c(a)-\Psi_c(y)$ changes by at most $7.8$ times the box distance when the law is varied at fixed $c$. To see this, the integrand depending on $B$ is $K(B,a)-I(B,y)$. The full derivative in $a$, translating $B$ with $a$, is
\[
 -4\atanh a-\frac{2(2-c)a}{1-a^2}+
 \E\log\frac{2a+wu}{\sqrt{B^2+y^2}} .
\]
Its magnitude is below four by the box bounds. The integrand derivative in $w$ is
$\tfrac u2\log(w|u|(2a+wu)/(B^2+y^2))$,
extended by zero at $u=0$. Its magnitude is at most three, since $1\le(2a+wu)/(B^2+y^2)\le4$. Integrating from width zero bounds the integrand's variation from $u=0$ by $w(1-\log w)/2<.016$. This gives $4+3+50\cdot.016=7.8$. The bound is uniform in $y$, hence persists after maximizing the difference over $y$.

Here we use rational bounds from \texttt{anc/analytic.py}, detailed in Section~\ref{sec:checks}. For the two signs take $c=q_0\pm10^{-12}$ and trial parameters
\[
 a=.3530763364566116003\pm2\cdot10^{-12},\enspace
 w=.0038941478187570520,\enspace y=.32199965079773396
\]
with matching signs and the eight cosine coefficients in the procedure \texttt{root}. The residual in~\eqref{eq:map} is below $2\cdot10^{-13}$, so the true distance is below $4\cdot10^{-13}$. The trial gap at the displayed height is above $4.8\cdot10^{-12}$ for the minus sign and below $-4.8\cdot10^{-12}$ for the plus sign. The trial slope has magnitude below $3.1\cdot10^{-12}$. Strong convexity bounds the increase in the gap upon optimizing the trial height by the square of this slope divided by four. Including the law error and arithmetic allowance leaves both signs with margin exceeding $1.5\cdot10^{-12}$. The gap is continuous by uniform contraction and compactness. This gives the desired zero.
\end{proof}

The next comparison avoids differentiating the solution of the integral equation. Fix \emph{any} zero in $\mathcal C$ for the remainder of the proof and use its law $B_*$ to define
\[
 B_c=B_*+2\big(\min(c,.26)-c_*\big),\qquad .17641\le c\le1 .
\]
Write $[\ell_c,r_c]$ for the translated support. The mean is $2\min(c,.26)$, and $.348<B_c<.525$. For $c\ge.26$ the lower endpoint exceeds $.515$. The minimizer $h$ of $\Psi_c$ is still interior. The upper bound on~\eqref{eq:psider} at $.28$ uses $(c,B)=(.17641,.525)$, and the lower bounds at $.41$ use $(.26,.348)$ and $(1,.515)$ in the respective ranges. The second derivative exceeds two throughout. Also $\Psi_c(h)>-1.33$. In fact
$4y\arctan y-c\log(1+y^2)\ge2.77y^2$,
$I(B_c,y)\ge I(.525,.28)>-.5$ and $2.77y^2-3.15y-.5>-1.33$ there.

\begin{lemma}\label{le:translate}
With the translated law, put $G_c(x)=\Phi_c(x)-\Psi_c(h)$. Then
\begin{align*}
 G_c(x)&\ge .35(c_*-c) &&(.17641\le c\le c_*,\ 0\le x\le r_c),\\
 G_c(x)&\le -.35(c-c_*) &&(c_*\le c\le.26,\ \ell_c\le x<1),\\
 G_c(x)&<-.018 &&(.26\le c\le1,\ \ell_c\le x<1).
\end{align*}
\end{lemma}
\begin{proof}
For $c<.26$ translate $x$ with $B_c$, keeping $x-2c$ and $y$ fixed. The possibly singular factor $(B_c-x)\log|B_c-x|$ is constant. Differentiation gives
\begin{align*}
 \frac{\dd}{\dd c}\big(\Phi_c(x)-\Psi_c(y)\big)
 &= -8\atanh x-\frac{4(2-c)x}{1-x^2}
    +\log\frac{1+y^2}{1-x^2}\\
 &\hspace{12mm}+2\E\log\frac{x+B_c}{\sqrt{B_c^2+y^2}} .
\end{align*}
For $x\ge.25$ this is at most
$-(6+4\cdot1.74)\cdot.25+.41^2+2\log(1+1/.348)<-.35$,
using $-\log(1-x^2)\le2\atanh x$. Below $c_*$ translate up to $c_*$ and use the height minimizing $\Psi_{c_*}$. The translated point lies at or below $r_*$, where the real potential is at least its value on the constant interval. Minimizing at $c$ only strengthens this comparison. For $0<x\le.25$ the derivative of the real potential is negative, since
\[
 \frac{\atanh(x/B_c)}{x}\le
 \frac1{.348(1-(.25/.348)^2)}<4+2(1.74).
\]
Above $c_*$ translate back down. The translated point is at least $\ell_*$ and the upper comparison at $c_*$ holds for every $y$.

For $.26\le c\le1$ keep the law fixed. The largest real potential occurs at $c=1$. Since $\partial_b K(b,x)=\tfrac12\log|b^2-x^2|\le0$ away from $b=x$, continuity allows us to replace $B_c$ by $b=.515$ for an upper estimate. On $[b,.52]$ use
$-4g(b)+\log(1-b^2)+K(b,.52)<-1.348$.
Beyond $.52$ the resulting deterministic potential has derivative below $-1$ at $.52$ and strictly decreasing thereafter. Compare with $\Psi_c(h)>-1.33$.
\end{proof}

\section{Transferring the profile to the finite grids}\label{sec:contour}
First take $T=t$, $s=0$, $c=L/T$ and the translated law of Lemma~\ref{le:translate}. We need the construction only for $.17641\le c\le c_*$ and the obstruction for $c_*\le c\le1$. The construction also works for a fixed profile with $L=cT+O(1)$, as used in Section~\ref{sec:weights}. We give the error estimates uniformly, since we will let $c$ approach $c_*$ with $T$.

\subsection{Rounding the sites}
For the construction round the cumulative sums of $p_{B_c}$ at positive nodes by successive differences of floors. Monotonicity and $0\le p_{B_c}\le1$ give
\[
 \#\{\text{selected positive sites at most }x\}
 =\frac T2\int_0^x p_{B_c}(v)\,\dd v+O(1)
\]
uniformly for $x\ge0$. Every site below the lower endpoint is selected, and none above the upper endpoint is selected. Since $\int_0^\infty p_{B_c}=\E B_c$, the discrepancy from the prescribed count $m_0$ is bounded. Correct it inside $|x-a_c|\le w/2$, where $a_c$ is the translated center. There both $p_{B_c}$ and $1-p_{B_c}$ are at least $.88/3$ by the angular density, so there are linearly many sites of either status.

In the obstruction use the largest odd $m_0$ at most $\min(L,.26T)$. Omit index one, then round on consecutive pairs of auxiliary indices $(2,3),(4,5),\ldots$ using the average of the two probabilities as one input to the cumulative rounding. A final unpaired index stays retained. The largest index is retained for large $T$, since it lies beyond the support. Correct a bounded number of whole pairs in the same interior interval. These omissions have the required parity. The count formula holds for the omitted $b_j$ and also for their partner $a_j$, since the partners are just $1/T$ away. Each retained $b_j$ lies above $\ell_c-O(1/T)$.

In either case let $S$ have roots at the chosen positive original sites and their negatives, using the $a_j$ corresponding to omissions in the obstruction. The counting measure $\mu_T$ of these roots differs by $O(1)$ on every interval from $T\nu$ where $\dd\nu(v)=p_{B_c}(|v|)\,\dd v/2$. In this notation the two ratios are
\begin{equation}\label{eq:R}
 R(z)=\frac{f(z)G(z)S(z)}{\sincG(z)^2}
 \times\begin{cases}
 1 &\text{for the construction},\\[2pt]
 z\displaystyle\prod_{j\ {\rm retained}}\frac{z^2-a_j^2}{z^2-b_j^2}
 &\text{for the obstruction}.
 \end{cases}
\end{equation}

\subsection{Real-axis estimates}
For bounded real $x$, the function $\log\max(|x-v|,1/T)$ has supremum norm and total variation $O(\log T)$ on $[-1,1]$. Partial summation gives
\begin{equation}\label{eq:logs}
 \int\log\max(|x-v|,1/T)\,\dd\mu_T(v)
 =T\int\log|x-v|\,\dd\nu(v)+O(\log T).
\end{equation}
The cost of removing the cutoff on the right is at most $T\int_0^{1/T}\log(1/(Tr))\,\dd r=1$. Changing the argument of the right integral by $O(1/T)$ costs $O(\log T/T)$ before multiplying by $T$, by integrating both logarithms near the singularity and the reciprocal distance elsewhere.

On any fixed compact subset of $(-1,1)$ the two infinite tails in~\eqref{eq:f} have combined log modulus
\[
 2T\int_1^\infty\log(1-x^2/v^2)\,\dd v+O(1)=-4Tg(x)+O(1).
\]
The finite part contributes $d\log(1-x^2)+O(1)$. For the construction, if $W(x)<0$ then $|x|\le r_c$. Remove a nearest selected site $v_*$ from~\eqref{eq:logs} at a cost $O(\log T)$. All remaining distances are at least $1/T$, and off the grid
\[
 \frac{|x-v_*|}{|\sincG(x)|^2}\ge\frac{4}{\pi^2 T^2}
\]
by the sine bound and $|x-v_*|<1$. Thus in this range
\begin{equation}\label{eq:primalreal}
 \log|R(x)|\ge T\Phi_c(|x|)-O(\log T).
\end{equation}

For the obstruction, at a retained $x=b_k$ every original distance is at least $1/T$ and $|\sincG(x)|=1$. The $k$th ratio in~\eqref{eq:R} has residue $(b_k^2-a_k^2)/(2b_k)=O(1/T)$. The moduli of ratios with $j<k$ are at most one. For $j>k$ they are at most
$(1+1/(2(j-k)))(1+1/(Tx))$,
giving only polynomial growth in the product. At $x\le.8$ we obtain
\begin{equation}\label{eq:dualreal}
 \log\left|\frac{H(x)}{U'(x)}\right|
 \le T\Phi_c(\max(x,\ell_c))+O(\log T).
\end{equation}
For $x\ge.8$, each factor $|x^2-a_j^2|$ is at most one, and $f$ is decreasing on $[0,1]$. Since $-4g(.8)+\log(1-.8^2)<-2$ and $d/T\ge1$, these remaining residues have moduli at most $\exp(-2T)$ for large $T$. The bounds hold on reflection as well.

\subsection{The rectangle and its saddle}\label{sec:rect}
Use the positively oriented rectangle $\Gamma$ with $|\Re z|\le X$, $|\Im z|\le h$, where $h$ minimizes $\Psi_c$ and
\[
 X=1+\frac1{4T^2}\quad\text{or}\quad 1+\frac1{8T^2}.
\]
Both choices lie below $1+1/(Td)$, the first positive zero of $f$. All enclosed sine zeros are removable in $H$, and $H$ is positive on the enclosed real segment. The construction has $R(\ii h)<0$ by the parity of $N+1-m_0$. For the obstruction, $R(\ii h)$ is positive imaginary since $m_0$ is odd and $\sincG(\ii h)^2<0$.

Near $h$ we have
\begin{equation}\label{eq:imaglocal}
 \log|R(\ii y)|=T\Psi_c(y)+O(1)
\end{equation}
with $O(1)$ error also after one or two derivatives. To see this, the two tails contribute
$2T\int_1^\infty\log(1+y^2/v^2)\,\dd v
=T(4y\arctan y-2\log(1+y^2))$
up to $O(1)$, the finite factors give $d\log(1+y^2)+O(1)$ and the sine gives $-\pi Ty+O(1)$. For the tails the kernels and their required derivatives have integrable variation in $v$, with inverse-square decay. The finite scaled denominators differ from one by at most $1/T$. For $S$ use the bounded count discrepancy with smooth kernels. Finally the retained ratios have total log modulus and log derivatives $O(1)$ by pairing points at distance $1/T$ away from the real axis. These arguments apply to derivatives on a fixed small complex disk about $\ii h$, where a local logarithm has third derivative $O(T)$. Its imaginary part on the imaginary axis is constant by the signs just established. Taylor expansion in the horizontal direction gives, uniformly for bounded real $w$,
\begin{equation}\label{eq:local}
 \frac{R(\ii h+w/\sqrt T)}{R(\ii h)}
 =\exp(-\Psi_c''(h)w^2/2)+o(1).
\end{equation}

To justify integration, put $z=u+\ii v$, $q=T/\nu$ for a factor of~\eqref{eq:f} and $\kappa=d/T$. The identity
\[
 |1-q^2z^2|^2=(1+q^2v^2)^2-q^2u^2(2-2q^2v^2-q^2u^2)
\]
and $\log(1-x)\le-x$ give a log loss from the imaginary-axis modulus of at least
$u^2 q^2(1-q^2v^2-q^2u^2/2)/(1+q^2v^2)^2$.
Summing yields, uniformly throughout the rectangle,
\begin{align}
 \log\frac{f(\ii v)}{|f(u+\ii v)|}
 &\ge Tu^2\big(\mathcal D_\kappa(v,u)+o(1)\big),\label{eq:loss}\\
 \mathcal D_\kappa(v,u)
 &=\frac2{1+v^2}-\frac{u^2}{3}+
 \kappa\frac{1-v^2-u^2/2}{(1+v^2)^2}.\nonumber
\end{align}
In the two tails substitute $q=1/\xi$ in the integrals for $\xi\ge1$, use $(q/(1+v^2q^2))'=(1-v^2q^2)/(1+v^2q^2)^2$, and discard the denominator in the negative $u^2$ term. The finite terms have $q=1+O(1/T)$. For $|v|\le.41$, $|u|\le1.001$ and $\kappa\ge1$, the displayed loss coefficient exceeds $1.62$.

On the horizontal sides, the second $u$ derivative of $T^{-1}\log|S(u+\ii h)|$ equals, up to $O(1/T)$,
\[
 \frac12\E\left[
 \frac{u+B_c}{(u+B_c)^2+h^2}-\frac{u-B_c}{(u-B_c)^2+h^2}\right]\le\frac1{2h}.
\]
By evenness the log gain is at most $Tu^2(1/(4h)+o(1))$. Since $1/(4h)<.9$, and the sine ratio and retained factors cost only a bounded multiplier, we have
$|R(\ii h+u)/R(\ii h)|\le C\e^{-.6Tu^2}$ for large $T$.

On a vertical side $f(\ii v)\le\e^{4Tv^2}$ by summing inverse squares. Each selected pair satisfies $|z^2-a_j^2|\le|z|^2$, with the analogous inequality for selected nodes of either parity, since $.525^2<2(1-.41^2)$. There are at most $.26T+O(1)$ positive choices. Their growth is at most $\exp(.27Tv^2+O(1))$. On the right side $|(z-a_j)/(z-b_j)|\le1$ and $|(z+a_j)/(z+b_j)|\le 1+1/T$, and reflection gives the left side. The inverse squared sine is $O(T^2\e^{-\pi T|v|})$, by the hyperbolic sine for $T|v|\ge1$ and the real separation of $TX$ from the sine lattice otherwise. As $4.27|v|<\pi$, the vertical modulus is $O(T^2\e^{-1.6T})$. This is exponentially smaller than the saddle by~\eqref{eq:imaglocal}.

\subsection{The sign in both directions}
For the construction take real $x$ away from the nodes, choosing the farther $X$ so that $||x|-X|\ge1/(16T^2)$. Put
\[
 I_T(x)=\frac1{2\pi\ii}\oint_\Gamma R(z)\frac{z}{z^2-x^2}\,\dd z .
\]
The kernel is the average of the Cauchy kernels at $x$ and $-x$. The function $(H-P_0)/W$ is analytic in the rectangle. The proper rational part $P_0/W$ against the Cauchy kernel has sum of all finite residues zero, with the kernel pole excluded when $|x|>X$. Hence
\begin{equation}\label{eq:intid}
 P_0(x)=\mathbf1_{\{|x|<X\}}H(x)-W(x)I_T(x),
\end{equation}
where the first term is defined to be zero outside the rectangle. The normalized kernel $z(h^2+x^2)/(z^2-x^2)$ is uniformly bounded on the horizontal sides and $O(T^2)$ on the vertical sides. At the upper saddle its value is $-\ii h$, uniformly also as $|x|\to\infty$.

The upper side is traversed right to left. Combining the two sides using~\eqref{eq:local} and the Gaussian bound gives
\begin{equation}\label{eq:primalasym}
 \frac{(h^2+x^2) I_T(x)}{R(\ii h)}
 =\frac h{\pi\sqrt T}
 \left(\sqrt{\frac{2\pi}{\Psi_c''(h)}}+o(1)\right).
\end{equation}
The error is uniform in real $x$ and the allowed parameters. Indeed, after $u=w/\sqrt T$ first discard a uniformly small Gaussian tail and use the uniform Taylor estimate on the remaining bounded interval. The normalized kernels have uniformly bounded first derivatives there. The integral is real by conjugation and $I_T(x)<0$ for large $T$.

For $W(x)>0$, equation~\eqref{eq:intid} gives positivity directly. For $W(x)<0$ we have $|x|\le r_c$. By~\eqref{eq:primalreal}, Lemma~\ref{le:translate} and~\eqref{eq:imaglocal},
\[
 \log|R(x)|-\log|R(\ii h)|\ge .35T(c_*-c)-O(\log T).
\]
Thus $|R(x)|>|I_T(x)|$ if $c_*-c\ge C_0\log T/T$ for a sufficiently large fixed $C_0$. The interpolant is positive here as well, and at nodes by definition. Applying Lemma~\ref{le:phase} on each parity gives codes for $L=\lfloor c_*T-C_0\log T\rfloor$.

For the obstruction integrate $R$ itself, now odd. The sign of its imaginary value at the upper saddle gives
\[
 \frac1{2\pi\ii}\oint_\Gamma R(z)\,\dd z
 =-\frac{|R(\ii h)|}{\pi\sqrt T}
 \left(\sqrt{\frac{2\pi}{\Psi_c''(h)}}+o(1)\right).
\]
This equals the left side of~\eqref{eq:dual} plus the auxiliary residues of $H/U$. When $c-c_*\ge C_0\log T/T$, increasing $C_0$ if necessary, the sum of the absolute auxiliary residues is $o(|R(\ii h)|/\sqrt T)$. Indeed~\eqref{eq:dualreal} and Lemma~\ref{le:translate} give an exponential factor at most $\exp(-T\min(.35(c-c_*),.018))$ up to polynomial costs, including the $O(T)$ residues. Those beyond $.8$ already have a fixed exponential gap. This contradicts~\eqref{eq:dual}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:alt}]
The largest feasible $L$ is $c_*t+O(\log t)$ since $T=t$ here, $d\le t$ was ruled out, and $d>2t$ gives larger length. Multiplying $2t-L$ by $2t+1$ proves the asserted estimate. It holds for every zero in Lemma~\ref{le:root}, so any two such zeros coincide by uniqueness of the limiting coefficient. The enclosure in that lemma gives the stated numerical interval.
\end{proof}

\section{Improving the coefficient by changing the probabilities}\label{sec:weights}
The obstruction in Section~\ref{sec:contour} uses the probabilities in~\eqref{eq:alternating}. Adding $2s$ intervals permits a degree-$2s$ multiplier without changing the alternating moment identities. We choose its zeros to reduce the imaginary-axis value in the contour estimate while keeping the whole horizontal integral under control.

\subsection{An elementary Hermite estimate}
Fix $m=10000$, $J_0=4m+1$ and $\Lambda=156400000$. Let $u_j$ be the $m$ positive roots of the physicists' Hermite polynomial $H_{2m}$ and put $r_j=u_j^2/\Lambda$.
\begin{lemma}\label{le:herm}
Write $R_0=.00026$, $A_0=.00002352$, $A_1=.000023523$. Then
\begin{align*}
 &0<r_j<R_0,\qquad A_0<\Big(\prod_{j=1}^m r_j\Big)^{1/m}<A_1,\\
 &\left|\prod_{j=1}^m(1-v^2/r_j)\right|
 =\left|H_{2m}(\sqrt{\Lambda}\,v)/H_{2m}(0)\right|
 \le \exp(.5006\Lambda v^2)\qquad(v\in\R).
\end{align*}
\end{lemma}
\begin{proof}
The Rodrigues formula $H_k(x)=(-1)^k\e^{x^2}(\dd/\dd x)^k\e^{-x^2}$ gives orthogonality to lower degrees by integration by parts. If there were fewer than $k$ real sign changes, multiplication by the product of the corresponding linear factors would contradict orthogonality. The roots are thus real and simple. The leading coefficient $2^{2m}$ and constant term $(-1)^m(2m)!/m!$ give $\prod r_j=(2m)!/(m!(4\Lambda)^m)$, so the geometric bounds are integer comparisons.

The function $F(x)=\e^{-x^2/2}H_{2m}(x)/H_{2m}(0)$ satisfies $F''+(J_0-x^2)F=0$ by differentiation. Its energy $F'^2+(J_0-x^2)F^2$ decreases from $J_0$ on the nonnegative axis since the derivative is $-2xF^2$. Up to $\sqrt{J_0}$ this gives $|F'|\le\sqrt{J_0}$ and $|F|\le J_0+1$. Beyond this point $F^2$ is convex and tends to zero. It is therefore nonincreasing and has no zero there, since a zero would force it to vanish on a ray. Hence $r_j<J_0/\Lambda<R_0$.
For $x^2\le J_0/2$ the energy gives $|F|\le(1-x^2/J_0)^{-1/2}\le\e^{x^2/J_0}$. For $x^2\ge J_0/2$ use $J_0+1<\e^{12}<\e^{.0006J_0/2}$. Evenness completes the bound.
\end{proof}

\subsection{Choosing the weights and the height}
Take
\[
 c=.177169,\qquad \delta=1/3300,\qquad
 s=2m\left\lfloor\frac{t}{3299(2m)}\right\rfloor,\quad T=t+s,\quad
 L=\lfloor cT\rfloor,\quad d=2t-L.
\]
We have $s\le\delta T$, $s=\delta T+O(1)$, $d>t$ for large $t$, and $d/T=2-2\delta-c+O(1/T)$. At a height $h$ specified below put
\[
 P_r(z)=((z-\sqrt r)^2+h^2)((z+\sqrt r)^2+h^2),\qquad
 P(z)=\prod_{j=1}^m P_{r_j}(z).
\]
Use probabilities proportional on each parity to $\binom Mi V_i$ with
\[
 V_i=P\big((i-T-1/2)/T\big)^{s/(2m)},\qquad
 G(z)=\big[P(z-1/(2T))P(z+1/(2T))\big]^{s/(2m)} .
\]
The multiplier $V_i$ is positive with degree $2s$ in $i$, exactly as required in Section~\ref{sec:interp}.

Our new $c$ lies outside the interval of Lemma~\ref{le:flat}. Instead of a fixed point, choose the explicit law
\[
 \begin{aligned}
 B&=a+w\cos\theta,&
 \rho(\theta)&=1+d_1\cos\theta+d_2\cos(2\theta),\\
 w&=.00384214,& a&=2c-wd_1/2,\\
 d_1&=.070949,&d_2&=.00024755.
 \end{aligned}
\]
Here $\rho$ is the density relative to $\dd\theta/\pi$ on $[0,\pi]$. The mean is exactly $2c$, the support $[\ell,r]=[a-w,a+w]$ is contained in $[l,u]=[.350,.359]$, and $.88<\rho<1.12$. These are the only properties of the law needed in the construction's rounding and discrepancy estimates.

Suppress $c$ in $\Phi,\Psi$ and write $\langle\cdot\rangle$ for the average over $r_1,\ldots,r_m$. The real and imaginary exponents become
\begin{align*}
 \widetilde\Phi(x)&=\Phi(x)+
 \delta\big[\langle\log P_r(x)\rangle-2\log(1-x^2)\big],\\
 \widetilde\Psi(y)&=\Psi(y)+\delta\big[
 \langle\log((r+(h-y)^2)(r+(h+y)^2))\rangle-2\log(1+y^2)\big].
\end{align*}
The subtractions account for $2\delta T+O(1)$ fewer finite factors in~\eqref{eq:f}. Keeping the polynomial parameter fixed while differentiating in $y$, the saddle equation at $y=h$ is
\[
 0=\Psi'(h)+4\delta h\left(\left\langle\frac1{r+4h^2}\right\rangle
 -\frac1{1+h^2}\right).
\]
At $h_0=.32161$ the right side is below $-.000014$ even with the average replaced by $1/(4h_0^2)$. At $h_1=.32162$ it exceeds $.000032$ even with $1/(R_0+4h_1^2)$. Choose a root in between by continuity. As before $\Psi''>2$ there, using $B/(B^2+y^2)\le1/(2y)$. The arithmetic for this law is in \texttt{anc/tilt.py}.

\subsection{Keeping one dominant saddle}
The zeros on the horizontal sides give no poles. A fixed disk about $\ii h$ of radius less than $\min_j\sqrt{r_j}/2$ contains no zero of the shifted weight factors for large $T$. At the center the shifted product is positive by conjugacy and evenness. On the disk the shifts cost $O(1/T)$ per copy in the log and its first three derivatives. Integer rounding costs $O(1)$ in the full log and these derivatives. Thus~\eqref{eq:imaglocal} and~\eqref{eq:local} hold with the new exponent, using logarithms only locally.

For all real $u$ one has
\[
 \frac{|P_r(u+\ii h)|}{P_r(\ii h)}
 =\left|1-\frac{u^2}r\right|
 \frac{\sqrt{((u-\sqrt r)^2+4h^2)((u+\sqrt r)^2+4h^2)}}{r+4h^2}
 \le\left|1-\frac{u^2}r\right|\e^{u^2/(4h^2)}
\]
by arithmetic--geometric mean. Apply Lemma~\ref{le:herm} at the two shifts. The log gain of $G$ over the saddle is at most $\beta Tu^2+O(1)$ with
$\beta=2.374>\delta(.5006\Lambda/m+1/(4h^2))$.
The constant absorbs the shifted normalization and shift squares. There is also a height-independent bound on the rectangle. Every shifted quadratic has modulus below $1.3$ for large $T$, since $\sqrt{R_0}<.017$ and $1.018^2+2h_1^2<1.3$. At the saddle $P_r(\ii h)=r(r+4h^2)$. Therefore the same log gain is bounded by $\alpha T+O(1)$ with
$\alpha=.0037>\delta\log(1.3^2/(4h^2 A_0))$.
These inequalities hold directly for moduli at zeros.

Set $\gamma=4/3$ and $v=u^2$. Since $\gamma v<\beta$ on the horizontal sides,
\[
 \min(\beta v,\alpha)\le v\big(\beta+\gamma(\alpha/\beta-v)\big).
\]
For $v\ge\alpha/\beta$ the difference from $\alpha$ is $(v-\alpha/\beta)(\beta-\gamma v)$, and for smaller $v$ the inequality is immediate. Also $\mathcal D_\kappa(h,u)\ge\mathcal D_\kappa(h,0)-\gamma v$ for $\kappa=2-c-2\delta$. The losses quadratic in $v$ cancel, leaving
\[
 \mathcal D_\kappa(h,0)-\frac1{4h}-\beta-\gamma\alpha/\beta>.000887
\]
using $h_1$ in the loss and $h_0$ in the reciprocal. By~\eqref{eq:loss} and the bound for $S$, the horizontal ratio is at most $C\e^{-.0008Tu^2}$. This also proves $\widetilde\Psi''(h)>0$. Indeed put $u=w/\sqrt T$ in the local expansion, pass to the limit for fixed $w$, then let $|w|$ increase in the resulting Gaussian inequality.

On vertical sides the extra polynomial costs at most $2\delta\log(1.3)+o(1)<.001$ per $T$, while $\mathcal D_\kappa>2.07$ on this narrower rectangle. The saddle exponent loses at most $.004$ from $\Psi(h)>-1.33$ since $\delta\log(4h^2 A_0/(1+h^2)^2)>-.004$. Here $I(B,h)\ge I(.525,.28)>-.5$ and $4h\arctan h-c\log(1+h^2)\ge 2.77h^2$. Thus the sign and uniform integral estimate~\eqref{eq:primalasym} apply with $\widetilde\Psi$.

\subsection{A real-axis margin}
Put $C=\widetilde\Phi-\Phi$. We chose the two cosine coefficients to make $\widetilde\Phi$ decrease slowly throughout the transition. For $x=a+wv$, expand $F$ as in Lemma~\ref{le:flat}, now for the explicit law. With $T_k(\cos\phi)=\cos(k\phi)$ and $d_k=0$ for $k>2$, the logarithmic kernel identity gives
\[
 2\Phi'(x)=F_0-\log(w/2)+\sum_{k\ge1}(F_k+d_k/k)T_k(v)\qquad (|v|\le1).
\]
Expanding through order 12 with the remainder bounds of Section~\ref{sec:checks} gives
\[
 |F_0-\log(w/2)+.00481881|<10^{-8},\qquad
 \sum_{k\ge1}|F_k+d_k/k|<5.13\cdot10^{-7}.
\]
For $x>0$, the identity $P_r(x)=(x^2+h^2-r)^2+4rh^2$ yields
\[
 \frac{C'(x)}x=4\delta\left\langle
 \frac{x^2+h^2-r_j}{(x^2+h^2-r_j)^2+4r_jh^2}+\frac{1}{1-x^2}
 \right\rangle .
\]
Set $D_1=l^2+h_0^2-R_0$. For $l\le x\le u$,
\begin{align*}
 C'(x)&\ge4\delta\left[\frac{u}{u^2+h_1^2}
 \left(1-\frac{4R_0h_1^2}{D_1^2}\right)+\frac{l}{1-l^2}\right],\\
 C'(x)&\le4\delta\left[\frac{l}{l^2+h_0^2-R_0}+\frac{u}{1-u^2}\right].
\end{align*}
Here $x/(x^2+q)$ decreases for $x^2>q$ and $(1+z)^{-1}\ge1-z$ for $z\ge0$. The two bounds lie between $.002352$ and $.002380$. Combining the unrounded bounds with the cosine series gives
\[
 -.00006<\widetilde\Phi'(x)<-.000029\quad(\ell\le x\le r).
\]

For $0<x<\ell$, the coefficient of $x^{2k}$ in $\Phi'(x)/x$ is
\[
 \frac{\E B^{-2k-1}-4}{2k+1}-2(2-c).
\]
It exceeds two at $k=1$ and is positive thereafter, since $u^{-2}>2$. The derivative of $C'(x)/x$ with respect to $x^2$ is bounded below by $-4\delta/(h_0^2-R_0)^2>-.12$. Thus $\widetilde\Phi'(x)/x$ increases to its negative value at the left endpoint of the support, with continuity there by the logarithmic kernel identity. Hence $\widetilde\Phi$ decreases on $[0,r]$.

For the construction $W$ can be negative only between its outermost simple roots, hence only for $|x|\le r$. On this interval $\widetilde\Phi(|x|)\ge\widetilde\Phi(a)-.00006w$. Using convexity of $\Psi$ on $[h_0,h_1]$ and the geometric mean bound gives
\begin{align*}
 \widetilde\Phi(|x|)-\widetilde\Psi(h)
 &\ge \min_{i=0,1}[\Phi(a)-\Psi(h_i)]-.00006w\\
 &\quad+\delta\log\frac{((a^2+h_0^2)^2-2R_0(a^2-h_0^2))(1+h_0^2)^2}
 {(1-a^2)^2 A_1(R_0+4h_1^2)}
 >9.93\cdot10^{-7}.
\end{align*}
Indeed $P_{r_j}(a)=(a^2+h^2)^2+2r_j(h^2-a^2)+r_j^2$. The minimum uses the concavity in height of the original gap, without placing its maximizer at the new saddle. Both shifted factors are positive and smooth along the relevant real interval, so~\eqref{eq:primalreal} holds with $\widetilde\Phi$ and the same order of error. The strict margin gives the required sign in~\eqref{eq:intid} for all sufficiently large $T$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:global}]
The two interpolants give phases by Lemma~\ref{le:phase}. Since $T/t\to1/(1-\delta)$, the constructed length $(2T+1)d$ divided by $t^2$ tends to
\[
 \frac{2(2-2\delta-c)}{(1-\delta)^2}=\frac{1984402959}{544170050}.
\]
Section~\ref{sec:spin} gave the other assertions.
\end{proof}

\section{Computational checks and scope}\label{sec:checks}
The included programs use the Python standard library and exact integers or rational numbers. Run them with assertions enabled. No optimizer or numerical approximation of a Hermite zero is needed.

\subsection{The spin computation}
The file \texttt{anc/verify.py} converts $b!p$ and $b!(p-2\mathcal T p)$ to monomial coefficients by the defining binomial sums and checks them again using the recurrence for $j!L_j$. It implements both half-line tests of Section~\ref{sec:spin}. The Sturm chain uses negative remainders and positive rescalings. For the ceiling comparison the program squares positive bounds using a Machin series for $\pi$.

The file \texttt{anc/finite.py} builds the cleared recurrence~\eqref{eq:spinrec}. It independently checks the coefficients at $2b+1$ lengths $n=b,\ldots,3b$ from the trace and self-adjointness recursion. These evaluations determine polynomials of degree at most $2b$ in $n$. The file \texttt{anc/sharp.py} combines the arrays for $X,Y$ and the modified arrays for $\bar q_n$. For the shift in~\eqref{eq:signs}, with $A/B=h$, it uses
\[
 B^b n^i (u-A/(Bn))^j
 =\sum_{k=0}^j\binom jk(-A)^{j-k}B^{b-j+k}n^{i-j+k}u^k
\]
before translating to $n=2400+y$. It also checks the 31 short cases. The seven-qubit example and the limitation on unmodified tests have separate checks in \texttt{seven.py} and \texttt{obstruction22.py}.

For a second construction of the large-length tables, \texttt{anc/crosscheck.py} computes the Casimir recurrence from trace and self-adjointness at 44 consecutive lengths. Newton interpolation reconstructs all 132 coefficient rows for the three expressions. A 45th length tests the result out of sample. For the two bounded intervals it compares all 88 transformed rows at 22 arguments, sufficient in degree 21.

\subsection{Numerical constants in the construction}
The file \texttt{anc/analytic.py} uses a rational trial density $1+\sum_{j=1}^8d_j\cos(j\theta)$ to bracket the fixed point and check the saddle bounds. In \texttt{anc/tilt.py} we instead use the exact two-cosine law from Section~\ref{sec:weights}. Both computations use the following error estimates.

Write $C_{jk}=(1+\mathbf1_{k>0})2^{-j}\binom{j}{(j-k)/2}$ for $0\le k\le j$ with $j-k$ even, and zero otherwise. Then
$\cos^j\theta=\sum_k C_{jk}\cos(k\theta)$,
so $\E u^j=C_{j0}+\tfrac12\sum_{k>0}C_{jk}d_k$. Expand the logarithms and reciprocals in~\eqref{eq:map} through order 12 around $2a,1+a,1-a$, using the same coefficients to convert the resulting polynomial to cosines. At $x=a$ the sole nonsmooth expectation is evaluated by
\[
 \E(u\log|u|)=-\log2\,\E u
 -\sum_{j\ge1}\frac{(-1)^j}{4j}(d_{2j-1}+d_{2j+1}).
\]
This follows from the log-sine identity in Lemma~\ref{le:flat}, with missing $d_j$ zero. For the smooth imaginary terms expand $1+\tfrac12\log(v^2+y^2)$ and $y/(v^2+y^2)$ in the ratio $(2awu+w^2u^2)/(a^2+y^2)$ along the segment from $a$ to $a+wu$ and integrate. These are the derivatives in $v$ of $I(v,y)+v$ and $\arctan(v/y)$.

All Taylor ratios have coefficient norm below $1/50$. For the density, the norm of the omitted $j$th power costs at most an extra factor $j$ in the weighted cosine sum, since that power has degree at most $j$. For the integrated terms only ordinary value error is needed. Summing the absolute prefactors in the displayed formulas, including the factors of four and the two geometric series, is bounded generously by $1000$. The total tail per estimate is bounded by
\[
 1000\sum_{j>12}j(1/50)^j<10^{-16}.
\]
For elementary functions, rescale logarithm arguments by powers of two to $[1,2]$ and expand $2\atanh((x-1)/(x+1))$ to 20 terms. The omitted tail is below $10^{-19}$ before rescaling, with at most 16 factors of $\log2$. Arctangents reduce by addition to arguments of magnitude at most $1/3$. The 20-term alternating series, together with $\pi=16\arctan(1/5)-4\arctan(1/239)$, gives elementary function errors below $2\cdot10^{-18}$. The residual estimates allow $2\cdot10^{-14}$ per value or coefficient sum. The elementary constants enter these expansions linearly with absolute coefficient sum below $1000$.

For the fixed point alone, we compare the trial width in logarithms, multiplying the residual by $.005$ since both widths are below $.005$. The cosine coefficient sum bounds the uniform density residual. After the contraction factor, each trial law lies within $4\cdot10^{-13}$ of its fixed point. For the height derivative, the only law dependence is through $\E\arctan(B/y)$. Subtracting the value at $u=0$ bounds its change by $(2+50\cdot.005)/.28$ times the distance. Including the series allowances, the errors in the gap and slope at the trial heights are below $3.2\cdot10^{-12}$ and $4\cdot10^{-12}$, respectively. The strict margins used in the proof include these allowances. Decimal output from the programs is for inspection only.

\newpage
\subsection{What is formalized}
The file \texttt{anc/Spin.lean} checks the implication from the weighted sign inequality to the length bound, the small preliminary cases and the rational comparison of the two constructions. The file \texttt{anc/Gap.lean} proves~\eqref{eq:gap}, reduces the short lengths to the displayed equality or the 31 cases, and combines the conditional arithmetic statements. We used Lean 4.36.0. The spin decomposition, trace identity, projector inequalities and analytic estimates remain mathematical arguments in this paper. The sign checks and numerical inequalities rely on the exact programs.

\paragraph{Checks for Appendix~\ref{sec:companion}.}
The file \texttt{anc/eta.py} uses integer square roots and rational logarithm estimates to bound the coefficient in the logarithmic correction to the length. The file \texttt{anc/check-adjoint.py} compares two ways of computing the coefficient pairing in Lemma~\ref{le:laurent}. It evaluates the operator on monomials and separately computes the Laurent coefficients of its adjoint. For each polynomial tested, the comparison includes zero shift, two positive shifts and a factor with a pole outside the annulus. All $2{,}352$ equalities in this check use exact fractions. They test the algebra of the shift. The estimates uniform in the degree and the existence argument are given in the appendix.

\subsection{Interpreting the bounds}
For orientation, take $t=2$ and hence $D=5$. Inequality~\eqref{eq:finite} requires $n\ge17$ by rounding up. The same rounding at $t=1$ gives seven, and the equality code realizes that length. At general $t$, the inequality is a necessary condition. The upper bound in Theorem~\ref{th:global} supplies no length guarantee at a specific small $t$.

Within the alternating family there is another distinction. For $s=1$ the two additional sites save $(3/\eta)t\log t+O(t)$ qubits, relative to $N_{\alt}(t)$. With $s=\lfloor\sqrt t\rfloor$ the saving is $(3/(2\eta))t^{3/2}\log t+O(t^{3/2})$. Both savings are of smaller order than the length. The fixed positive fraction regime in Corollary~\ref{co:app-fraction} is where the leading coefficient itself changes. Theorem~\ref{th:global} gives an explicit coefficient by a separate construction that does not require choosing the unspecified threshold in the corollary.

\paragraph{Contributions and disclosure.}
Dylan Souvage directed the project. OpenAI Codex developed the argument, wrote the manuscript, implemented the certificates and carried out computational checks. Additional Codex runs examined the proofs. Kiro Crew tested the earlier construction and small spin identities. Gemini answered mathematical questions about normalization and the interpolation criterion. The model responses are not used as evidence in the proof.

\clearpage
\appendix
\section{Uniform length savings on two alternating supports}
\label{sec:companion}

We now allow arbitrary amplitudes on each of the two parity supports
in Section~\ref{sec:interp}. The number of extra intervals will vary.
The result quantifies the savings near zero extra fraction and gives
a second term for Theorem~\ref{th:alt}. It concerns this family of
supports only.

For integers $t\ge1$, $s\ge0$ set $T=t+s$, $M=2T+1$. Let
$N^{[s]}(t)$ be the minimum of $n=Md$ over positive integers $d$
such that two unit vectors
\[
 |\psi_b\rangle=\sum_{\substack{0\le i\le M\\i\equiv b\pmod2}}
                         a_i |di\rangle_n,\qquad b=0,1,
\]
satisfy~\eqref{eq:KL}. The $a_i$ can be complex or zero.
Write $L_{\max}$ for the largest feasible $L=2t-d$.
Spacings $d>2t$ are feasible, so these extrema exist.
All logarithms are natural. The constant $c_*$ comes from
Lemma~\ref{le:root} and $\eta>0$ is defined in~\eqref{eq:app-eta} below.

\begin{theorem}\label{th:app-uniform}
There is an $\epsilon_0>0$ such that for all sufficiently large
$t$ and $0\le s\le\epsilon_0t$,
\[
 L_{\max}=c_*T+
 \frac{\log T+3s\log(T/(s+1))}{2\eta}+O(s+1)
\]
with a uniform implied constant. In particular $N^{[0]}=N_{\alt}$ and
\begin{align*}
 N_{\alt}(t)&=(4-2c_*)t^2-\eta^{-1}t\log t+O(t),\\
 N_{\alt}(t)-N^{[s]}(t)&=\frac3\eta\,ts\log(t/s)+O(ts)
                         \qquad(1\le s\le\epsilon_0t).
\end{align*}
\end{theorem}

Thus for fixed $s$ the coefficient of $-t\log t$ in the length
is $(3s+1)/\eta$. Every $s=o(t)$ gives the same leading coefficient
$4-2c_*$. At a small positive fraction the leading behavior changes.

\begin{corollary}\label{co:app-fraction}
For $\epsilon>0$ write $A_-(\epsilon),A_+(\epsilon)$ for the
liminf and limsup of $N^{[\lfloor\epsilon t\rfloor]}(t)/t^2$ as
$t\to\infty$. Both obey
\[
 A_\pm(\epsilon)=4-2c_*-\frac3\eta\epsilon\log(1/\epsilon)
                  +O(\epsilon)\qquad(\epsilon\downarrow0).
\]
In particular each sufficiently small fixed positive fraction gives
a strict improvement over the original alternating coefficient.
\end{corollary}
\begin{proof}
For each fixed $0<\epsilon<\epsilon_0$ apply
Theorem~\ref{th:app-uniform} at $s=\lfloor\epsilon t\rfloor$.
After division by $t^2$ the error in either limit is bounded by
the same constant times $\epsilon$.
\end{proof}

\paragraph{Proof strategy.}
We first work along an arbitrary sequence with $s=o(t)$, including
bounded $s$. Write $p=s+1$ and $\tau=p/T$. In this appendix $p$
denotes the scale, and we refer to the grid parities as even or odd.
We need three improvements on the contour argument. First we
round the site law with bounded one-sided errors in the real
logarithms. Second we cancel $s$ local moments for the construction.
Third we show that every degree-$2s$ multiplier admits a dual test
of comparable strength. A weighted estimate on a fixed annulus
makes the last two arguments uniform in $s$.

\paragraph{Reduction to polynomial probabilities.}
Put $\pi_i=|a_i|^2$. Equal diagonal entries of the $2t$-site
marginals imply
\[
 \sum_{i=0}^M(-1)^i\pi_i A(i)=0\qquad(\deg A\le2t).
\]
Indeed diagonal entries require $w=w'$ regardless of the spacing.
The polynomials $(w)_{\underline u}(n-w)_{\underline{2t-u}}$,
$0\le u\le2t$, have triangular evaluations with nonzero diagonal
at $0,\ldots,2t$, since $n\ge2t$. Substituting $w=di$ preserves
the span. The kernel of the displayed equations has dimension
$M-2t=2s+1$. Alternating differences thus give exactly
\[
 \pi_i=\binom Mi V_i,\qquad
 V_i=V((i-T-1/2)/T),\qquad \deg V\le 2s ,
\]
since the right side supplies that many independent columns.
Here $V$ is real, nonnegative at all the indices and not identically
zero. Conversely a positive multiplier gives equal normalization
sums and can be rescaled by a common positive constant. For $s=0$
this proves $N^{[0]}=N_{\alt}$.

At most $2s$ indices vanish, and each touches at most one edge
of each lower-endpoint parity. The shorter grid still has a nonzero
term for $T>2s$, so $L\ge T-1$ is impossible by~\eqref{eq:mom}.
For $L<N$ the necessary direction of Lemma~\ref{le:phase} uses
no division by an amplitude and remains valid. At a zero amplitude
one can assign any phase. In the obstruction only the bare ratios
will have a prescribed phase on the imaginary axis. We allow
\[
 G(z)=V(z-1/(2T))V(z+1/(2T))
\]
to be asymmetric and to change sign away from the prescribed nodes.
The construction will use $V>0$ on the entire real line and $d>t$,
so the sufficient direction still applies.

\subsection{The local profile and the rate derivative}
\label{sec:app-profile}

Throughout a small closed neighborhood of $c_*$ strictly inside
$\mathcal C$, use the fixed point of Lemma~\ref{le:flat} at each $c$.
Write
\[
 \lambda(c)=\Phi_c(a),\qquad
 \xi(c)=\Psi_c(h),\qquad g_0(c)=\lambda(c)-\xi(c)
\]
where $h$ minimizes $\Psi_c$ as before. All three functions use that
fixed point. Set
\[
 \begin{gathered}
 M_0=a^2+w^2,\qquad R_1=2aw,\qquad
 F_+(q)=q+\sqrt{q^2-1}\quad(q>1),\\
 U_1=F_+((1-M_0)/R_1),\qquad V_1=F_+((h^2+M_0)/R_1).
 \end{gathered}
\]
Define
\begin{equation}\label{eq:app-eta}
 \eta=\left.\log\frac{U_1V_1+1}{U_1+V_1}\right|_{c=c_*}.
\end{equation}
We will prove $g_0'(c_*)=-\eta<0$.

The fixed point is smooth in $c$ locally. Indeed~\eqref{eq:map} is
smooth on a neighborhood of the fixed point in the normalized affine
space used there. The logarithms and reciprocals defining $F$ extend
analytically to a fixed disk $|v|<1+\epsilon$, and derivatives in the
parameters have the same property by the box bounds. This justifies
parameter derivatives of the weighted cosine series by the power-series
estimate in Lemma~\ref{le:flat}. The derivative in the fixed-point
variables has norm below $1/2$, so the implicit function theorem applies.
The saddle is smooth by $\Psi_c''(h)>2$. Smoothness of $\lambda$ follows
also by writing $(B-a)\log|B-a|=w u(\log w+\log|u|)$ in its defining
average.

The function $p_c(v)=\Pr(B\ge v)$ for $0\le v\le1$ is differentiable
in $c$ with values in $L^{3/2}$. To see this, write it as the angular
integral up to $\arccos((v-a)/w)$, clamping the argument to $[-1,1]$.
The angular primitive as a function of the clamped argument has weak
derivative bounded in modulus by a constant times
$(1-u^2)^{-1/2}$ on $(-1,1)$ and zero elsewhere. This belongs to
$L^{3/2}$. Translation and positive dilation of this primitive are
differentiable in $L^{3/2}$ on bounded intervals, as follows by
integrating its derivative and using continuity of translations and
dilations in $L^{3/2}$. The changing angular density is smooth in the
supremum norm. In particular $\partial_c p_c$ vanishes outside $[\ell,r]$.

Let $\sigma$ be the pushforward of $\tfrac12\partial_c p_c(v)\,\dd v$
under $v\mapsto v^2$. It has mass one since $\int p_c=2c$, and an
$L^{3/2}$ density on $[\ell^2,r^2]$ since $\ell$ stays positive.
Consider
\[
 \mathcal G(z)=
 \int\log|z-s|\,\dd\sigma(s)-\log|z-1|-\lambda'(c).
\]
The integral term is continuous, by H\"older's inequality and local
$L^3$ continuity of the logarithm under translation. For complex
arguments approaching the interval the same conclusion follows by
bounding the negative part by that for the real part of the argument.
At every $x\in(\ell,r)$, differentiation of $\Phi_c(x)=\lambda(c)$
at fixed $x$ gives $\mathcal G(x^2)=0$. Indeed the site term is
$\tfrac12\int p_c(v)\log|x^2-v^2|\,\dd v$. By continuity the two
endpoints also have zero boundary value. The mass identity makes
$\mathcal G$ bounded at infinity.

The map $\zeta$ inverse to $z=M_0+R_1(\zeta+\zeta^{-1})/2$ with
$|\zeta|>1$ takes the complement of the segment onto the exterior
disk. Hence
\[
 \mathcal G(z)=
 \log\left|\frac{U_1\zeta(z)-1}{\zeta(z)-U_1}\right|.
\]
Both sides have the same logarithmic pole at $1$, vanish on the
segment, and are bounded at infinity. Their difference vanishes by
the maximum principle, with the two removable singularities filled in.
Since $\zeta(-h^2)=-V_1$ and the height is stationary,
\[
 -g_0'(c)=\mathcal G(-h^2)=
 \log\frac{U_1V_1+1}{U_1+V_1}>0 .
\]
The last inequality follows from $(U_1-1)(V_1-1)>0$.

\paragraph{Numerical enclosure.}
For reference, $.2048890331<1/\eta<.2048890336$.
At fixed input the derivative of~\eqref{eq:map} in $c$ has norm
at most two in the metric of Lemma~\ref{le:flat}. The first component
has derivative two. For the other two the bounds are
$.005\cdot 4u/(1-u^2)$ and $.02\cdot .005\cdot4(1+u^2)/(1-u^2)^2$
at $u=.36$, using the same power-series norm.
By contraction the fixed point moves by at most four times the
change in $c$. Its distance at $c_*$ from the minus-sign trial in
Lemma~\ref{le:root} is therefore below $8.4\cdot10^{-12}$.
Apply~\eqref{eq:psider} at the trial height. Its explicit derivative
in $c$ has modulus at most one, and the law contributes at most
$(2+50\cdot .005)/.28$ times the distance, as in
Section~\ref{sec:checks}. Including $4\cdot10^{-12}$ for the trial
slope and its evaluation error, the derivative has magnitude below
$2\cdot10^{-10}$. Thus $h$ differs from the trial height by less
than $10^{-10}$ by strong convexity.
The file \texttt{anc/eta.py} propagates these bounds through
\eqref{eq:app-eta} using rational square-root enclosures and the
logarithm estimates in Section~\ref{sec:checks}. The quotient inside
the logarithm increases in both arguments above one.

\subsection{Rounding a density with square-root edges}

Write $L_\Delta(x,v)=\log\max(|x-v|,\Delta)$. On the positive half-line
use the grid $g+(j+1/2)\Delta$ for $j\ge0$, with $0\le g=O(\Delta)$.
The following bounds are uniform in the chosen neighborhood of $c_*$.

\begin{lemma}\label{le:minority}
Suppose that $A=\Delta^{-1}\int_g^\infty p_c(v)\,\dd v$ is an integer.
For sufficiently small $\Delta$ there are two choices of a set
$\mathcal A$ of positive grid sites, both containing every site below
$\ell$ and none above $r$. Both have $O(1)$ count discrepancy on every
interval from the measure $\mathbf 1_{[g,\infty)} p_c(v)\,\dd v/\Delta$.
For bounded real $x$, put
\[
 D(x)=\sum_{v\in\mathcal A}L_\Delta(x,v)
       -\frac1\Delta\int_g^\infty p_c(v)\log|x-v|\,\dd v.
\]
The first choice has $A-2$ sites and $D(x)\ge-O(1)$ uniformly.
The second has $A+2$ sites and $D(x)\le O(1)$ uniformly.
\end{lemma}

\begin{proof}
Let $m$ satisfy $p_c(m)=1/2$. On $[\ell,m]$ we round the holes with
density $1-p_c$, and on $[m,r]$ we round the sites with density $p_c$.
On either interval use the distance $v$ from the outer edge as
coordinate. The minority density $q$ is increasing with
$0\le q\le1/2$ and $q(v)\asymp\sqrt v$. These uniform comparisons follow
from the angular density bounds, the positive lower bound on $w$ and
the fact that the median angle stays away from $0,\pi$.

Starting at the outer edge, form successive cells $I_j=[v_{j-1},v_j]$
of mass one under $q(v)\,\dd v/\Delta$. Leave between one and two
units of mass unassigned at the median end, by using one fewer than
the integer part of the available mass. Then
\[
 v_j\asymp(\Delta j)^{2/3},\qquad
 w_j=|I_j|\asymp \Delta^{2/3}j^{-1/3},\qquad
 \sup_{I_j}(q/\Delta)=O(1/w_j).
\]
Indeed $j\Delta\asymp v_j^{3/2}$ and
$\Delta\asymp\int_{I_j}\sqrt v\,\dd v\asymp w_j\sqrt{v_j}$.
Each width is at least $2\Delta$. The cell centroid $z_j$ is at least
$\Delta$ from either endpoint, since a probability of density at most
$1/(2\Delta)$ has mean at least $\Delta$ from its left boundary and
likewise from its right boundary.

In this coordinate the lattice has the form $\alpha+\Delta\mathbb Z$.
Round the cumulative sums of $(z_j-\alpha)/\Delta$ down and use their
successive differences as lattice indices. The resulting points $y_j$
satisfy $|y_j-z_j|<\Delta$ and
$|\sum_{j=i}^k(y_j-z_j)|\le\Delta$ on every consecutive run.
In particular each point lies in the interior of its own cell.

We claim that the quadrature error on the complete minority cells satisfies
\begin{equation}\label{eq:minority}
 -C-\tfrac32\log^+\frac1{|x|+\Delta^{2/3}}
 \ \le\
 \sum_j\left(L_\Delta(x,y_j)
 -\frac1\Delta\int_{I_j}q(v)\log|x-v|\,\dd v\right)\ \le\ C ,
\end{equation}
where $x$ is expressed in the same edge coordinate and
$\log^+ y=\max(0,\log y)$.
Let $k$ be the cell containing $x$, using the nearest end cell outside
the covered range. For $|j-k|\ge2$, put $d_j=\dist(x,I_j)$.
Taylor expansion at $z_j$ gives the error
\[
 (y_j-z_j)/(z_j-x)+O(w_j^2/d_j^2)
\]
since $d_j\ge2\Delta$ and the linear term integrates to zero.
The linear errors sum to $O(1)$ by partial summation on either side,
using the rounded cumulative sums and monotonicity of $1/(z_j-x)$.
For $j>k+1$ we have $w_j/d_j=O(1/(j-k-1))$.
For $j<k-1$ the intervening widths give
$w_j/d_j=O((k/j)^{1/3}/(k-j-1))$.
The squared ratios sum to $O(1)$, splitting the latter sum at $k/2$.

For the at most three remaining cells, the error is bounded if
$d_j\ge w_j$, defining $d_j$ as above. Otherwise the continuous
average is $\log w_j+O(1)$ by rescaling to a unit interval with bounded
density. The discrete value lies between $\log\Delta$ and $\log(2w_j)$.
Since $|x|+\Delta^{2/3}=O(v_j)$ in this case, we have
$w_j/\Delta=O((|x|+\Delta^{2/3})^{-1/2})$.
This proves~\eqref{eq:minority}.

It remains to join the two roundings at the median. Let $s_-,s_+$ be
the ends of the completed cells nearest to $m$, in the original coordinate.
Both are between $2\Delta$ and $O(\Delta)$ from $m$.
Choose a grid-cell boundary $b$ within $\Delta/2$ of $m$.
Use the full midpoint grid between $g$ and $b$, remove the rounded
holes on the left, and add the rounded sites on the right.
The full midpoint rule has bounded log error by the same second-order
estimate away from $x$ and the bounded rescaled error in nearby cells.
The required adjustment to reach $A$ sites is the integer
\[
 \Delta^{-1}\left(\int_b^{s_+}p_c(v)\,\dd v
        -\int_{s_-}^b(1-p_c(v))\,\dd v\right).
\]
It is in $\{-1,0,1\}$ since replacing $b$ by $m$ changes it by at most
$1/2$ and the two unassigned masses lie in $[1,2)$. When needed, remove
one site between $s_-$ and $b$ or add one between $b$ and $s_+$.
Each interval has length at least $3\Delta/2$. The residual error
measure at the median has total mass zero, bounded variation, support
of length $O(\Delta)$ and continuous density bounded by $1/\Delta$ in
absolute value, apart from the possible single atom. Its log error
is bounded by subtracting the constant $\log(\Delta+|x-m|)$ and
rescaling near $m$.

Combining the two signs of~\eqref{eq:minority}, the resulting set of
$A$ sites has error bounded below by
$-C-\tfrac32\log^+(1/(|x-r|+\Delta^{2/3}))$
and above by
$C+\tfrac32\log^+(1/(|x-\ell|+\Delta^{2/3}))$.
For the lower estimate delete the two outermost selected sites at
the right, both within $O(\Delta^{2/3})$ of $r$.
For the upper estimate instead fill the two first holes at the left,
both within $O(\Delta^{2/3})$ of $\ell$.
Indeed, for a changed site $y$ within $O(\Delta^{2/3})$ of
$e\in\{\ell,r\}$ the triangle inequality gives
\[
 L_\Delta(x,y)\le C-\log^+\!\frac1{|x-e|+\Delta^{2/3}}
\]
for bounded $x$. Two changes with the favorable sign therefore
absorb the coefficient $3/2$ of the possible loss. Count discrepancy
is bounded since there was one point of the specified kind per complete
cell and only boundedly many changes.
\end{proof}

\subsection{Uniform contour estimates}\label{sec:app-contour}

Put $c_L=L/T$. In the construction take $c=c_L$ near $c_*$,
and on each grid use $m_0=L+2$ selected positive sites in
Section~\ref{sec:tests}. There is no parity restriction on $m_0$
for this construction. In the obstruction put
\[
 m=3p,\qquad c=c_L-m/T,\qquad
 m_0=\text{largest odd integer at most }\min(L-m,.26T)
\]
and use the centered even grid and the auxiliary pairs from
Section~\ref{sec:contour}. We only need the obstruction at $c\ge c_*$.
For $c$ near $c_*$ use the local profile just defined. In the
obstruction above that neighborhood use the translated law of
Lemma~\ref{le:translate}. Use $h$ for the minimizing height
of the chosen law and $\xi=\Psi_c(h)$. Choose the local range
strictly inside the range of smooth dependence, so that $c_L$ also
lies in that smooth range whenever $c$ is local and $T$ is large.
For either choice,
\[
 d/T=2-c+O(p/T),\qquad d/T\ge1-o(1).
\]
The first estimate includes the shift by $m/T$ in the obstruction.
The second follows from $L<T-1$.

\paragraph{Sites and real estimates.}
For the local profile only, adjust its parameter from $c$ to
$\hat c=c+O(1/T)$ for rounding. For the construction take
$\Delta=2/T$, with $g=\Delta/2$ on the even grid and $g=0$
on the odd grid. Put $2\hat c=g+(m_0+2)\Delta$. Since
$p_{\hat c}=1$ on $[0,g]$ and $\int p_{\hat c}=2\hat c$,
the first set of Lemma~\ref{le:minority} has exactly $m_0$ sites.
Reflect it for the negative sites. The omitted integral from $0$
to $g$ costs at most a constant in the lower bound for bounded
$x$, because its logarithm is bounded above. Fewer than three
sites have distance $<\Delta$ from $x$ and at most one has
distance $<\Delta/2$. For such a nearest site $v$ off $x$,
\[
 \frac{|x-v|}{|\sincG(x)|^2}
 \ge \frac4{\pi^2T^2|x-v|}\ge\frac{2\Delta}{\pi^2}.
\]
The other cutoff distances cost at most a factor of two each.
Let $R_{\rm b}$ denote~\eqref{eq:R} with the actual $d$ but with
$G$ omitted. If $W(x)<0$, then $|x|$ lies below the upper support
endpoint of the rounded law. By the preceding estimates and
Lemma~\ref{le:flat},
\begin{equation}\label{eq:app-real}
 \log|R_{\rm b}(x)|
 \ge T\Phi_{\hat c}(|x|)-O(p)\ge T\lambda(c_L)-O(p).
\end{equation}
On the compact real range in question, changing the finite-factor
count by $O(p)$ costs only $O(p)$ in the log. Smoothness absorbs
$T|\lambda(\hat c)-\lambda(c_L)|$ into a bounded error.

For the local obstruction write $d_0=2/T$, omit the auxiliary
index $1$, and group the remaining indices as $(2,3),(4,5),\ldots$.
In the coordinates of their original partners $a_j$ the pair
centers have spacing $\Delta=2d_0$ and $g=3d_0/2$.
Use $2\hat c=g+((m_0-1)/2-2)\Delta$. The second rounding
of Lemma~\ref{le:minority} then selects exactly $(m_0-1)/2$
omitted pairs. Retain an unpaired terminal index. Every retained
$b_k$ is at least $\ell_{\hat c}-O(1/T)$, and the last index
is retained. In particular the signs of $U'$ in
Section~\ref{sec:tests} are preserved. For a pair centered at $v$,
the product of its distances to a real $x$ is
$|(x-v)^2-d_0^2/4|\le\max(|x-v|,\Delta)^2$.
At a retained $x=b_k$ the singleton and the integral omitted at the
origin have bounded log cost. After reflection,
\[
 \log|S(x)|\le
 \frac T2\int_{-1}^1p_{\hat c}(|v|)\log|x-v|\,\dd v+O(1).
\]
For $x\le.8$ this gives the desired upper rate since
$\Phi_{\hat c}(x)\le\lambda(\hat c)+O(1/T)$.
Just left of $\ell_{\hat c}$ this uses a uniformly bounded derivative,
by the inverse-square-root density bound and H\"older's inequality
for the logarithmic kernel.

Write $\chi_j$ for retention. For $x=b_k$ the log modulus of
the remaining nonsingular product in~\eqref{eq:R} is
\[
 \sum_{\substack{j\le N/2\\j\ne k}}\chi_j
       \log\left|\frac{b_k^2-a_j^2}{b_k^2-b_j^2}\right|
 =\frac12\sum_{\substack{j\le N/2\\j\ne k}}\frac{\chi_j}{j-k}+O(1).
\]
The factors involving sums cost $O(1/T)$ each, and the other
ratios are $1+1/(2(j-k))$. By bounded interval discrepancy and
partial summation replace $\chi_j$ by $1-p_{\hat c}(b_j)$ at
bounded cost. Indeed replacing pairs by their two members
and translating to the auxiliary sites only changes counts by
bounded endpoint terms, and the monotone density has bounded
grid-sum error. Replacing $p_{\hat c}(b_j)$ by $p_{\hat c}(b_k)$
costs $O(1)$ since the density is uniformly $1/2$-H\"older.
The remaining harmonic difference is bounded above since
$k$ is a positive fraction of $T$ or larger. The singular ratio
has residue $O(1/T)$, so the total absolute sum of auxiliary
residues of the bare ratio is at most
\begin{equation}\label{eq:app-dualreal}
 \exp(T\lambda(c)+O(p)).
\end{equation}
The sites above $.8$ have the strict exponential margin from
Section~\ref{sec:contour}, unchanged since $d/T\ge1-o(1)$.
Here the local range is small enough that $\lambda(c)>-1.5$,
by continuity at $c_*$.
Above the local range use the original paired rounding and
Lemma~\ref{le:translate} instead. Those estimates have errors
$O(p+\log T)$ in the log and a fixed exponential gap, so the bare
residue sum is at most $\exp(T\xi-c_0T)$ for some $c_0>0$.

\paragraph{The bare saddle.}
By bounded site discrepancy, the argument of Section~\ref{sec:rect}
gives
\[
 \log|R_{\rm b}(\ii y)|=T\Psi_c(y)+O(p)
\]
near $h$ with the same error in the first two derivatives.
The local change $\hat c-c=O(1/T)$ only contributes a bounded
error by smoothness, and the coefficient $d$ contributes $O(p)$.
The height $h$ stays a uniform distance from $.28,.41$ by
compactness and the strict endpoint signs. Since $\Psi_c''>2$
near $h$, the bare log modulus has a stationary height
$h_T=h+O(p/T)$. Its value there is $T\xi+O(p)$ in the log,
as the additional change is $O(p^2/T)$.
The bare ratio has constant phase on the positive imaginary axis
and only real zeros and poles. Thus on a fixed small disk,
\[
 B(u)=R_{\rm b}(\ii h_T+u)/R_{\rm b}(\ii h_T)
\]
has an analytic logarithm vanishing at zero, with zero first
derivative. Its second derivative at zero is $-T\alpha$ with
$\alpha$ real, bounded above and bounded away from zero. The
third derivative is uniformly $O(T)$ as in Section~\ref{sec:rect}.
In particular
\[
 (\log B)'(u)=-T\alpha u+O(T |u|^2).
\]

The strict contour inequalities in Section~\ref{sec:rect} persist,
since $h_T$ stays inside the same interval and the loss has strict
slack at $\kappa=1$. On the horizontal sides
$|B(u)|\le C\exp(-c_1 T u^2)$ for real $|u|\le X$, and the
vertical sides have a fixed exponential loss relative to the
saddle since $\xi>-1.33$. These modulus estimates hold also on
the second construction grid at the first grid's exact height,
with normalization at that same height. Indeed horizontal decay
there uses only evenness of the bare modulus and the estimates
on $f,S,\sincG$. The two bare ratios normalized at the common
center have an analytic quotient uniformly bounded on a fixed
smaller disk. The $f$ factors cancel. The signed difference of
the two root measures has bounded interval counts by discrepancy
and the $L^1$ Lipschitz dependence of the profiles, since the
rounding parameters differ by $O(1/T)$. Partial summation gives
bounded logarithmic derivatives of the quotient of $S$ factors.
The two sine factors give the same conclusion by exponential decay
of the subdominant exponential. Integrating from the common center
proves the assertion.

\paragraph{Sign tests without evenness.}
For the construction take $V$ real, positive on the real line.
Here $\deg W=2D_0$ since $m_0=L+2$. Let $P_{\rm b}$ be the real
Hermite interpolant of $H$ modulo $W$ of degree below $2D_0$.
At real $x$ off the nodes take the more distant pair of vertical
sides as in Section~\ref{sec:contour} and set
\[
 I_T(x)=\frac1{2\pi\ii}\oint_\Gamma
       \frac{R_{\rm b}(z)G(z)}{z-x}\,\dd z .
\]
Then $P_{\rm b}(x)=\mathbf1_{\{|x|<X\}}H(x)-W(x)I_T(x)$, with
$H(x)$ evaluated only in the interior case. Indeed $(H-P_{\rm b})/W$
is analytic inside, and $P_{\rm b}(z)/(W(z)(z-x))$ is $O(z^{-2})$
at infinity, so its integral divided by $2\pi\ii$ is zero inside
and $-P_{\rm b}(x)/W(x)$ when the pole at $x$ is outside.
Thus if $|I_T(x)|\le K_T$ uniformly with $K_T>0$, take
$P_0=P_{\rm b}+2K_T W$. This gives strict positivity where
$W>0$ and matches the node values. Where $W<0$ it suffices to
have $|R_{\rm b}(x)G(x)|>3K_T$.

For the obstruction take any real polynomial $Q_{\rm test}>0$
on $[-1,1]$ of degree at most $2m$. Since
$\deg U-2D_0=3+2(L-m_0)\ge3+2m$, the residue argument for
$P_0Q_{\rm test}/U$ gives
\begin{equation}\label{eq:app-dual}
 \sum_j Q_{\rm test}(z_j)H(z_j)/U'(z_j)\ge0.
\end{equation}
The left side is the integral of $R_{\rm b}GQ_{\rm test}$ divided
by $2\pi\ii$, less its auxiliary residues. By the odd choice of
$m_0$ in~\eqref{eq:R}, the bare value at $\ii h_T$ is positive
imaginary. For an increasing-direction integral $A$ along the
upper side, orientation and conjugation give a horizontal contribution
$(\bar A-A)/(2\pi\ii)=-\Im A/\pi$.

\paragraph{A positive polynomial test.}
For later use, let a function $F_+$ be analytic and bounded by
$K\ge1$ on a fixed small disk about $\ii h_T$. Define $F$ by
$F_+$ there and by its conjugate reflection on a disjoint equal
disk about $-\ii h_T$. Put $W_0(z)=(z^2+h_T^2)^m$. The Hermite
interpolant $J_0$ of $F$, with multiplicity $m$ at both centers,
is real of degree below $2m$. Integrating over two fixed smaller
circles gives
\[
 J_0(z)=\frac1{2\pi\ii}\oint
 F(\zeta)\frac{W_0(\zeta)-W_0(z)}
      {W_0(\zeta)(\zeta-z)}\,\dd\zeta .
\]
The denominator factor $|W_0(\zeta)|$ is at least $c_3^m$
for some fixed $c_3>0$, and the divided difference in the numerator
is bounded by $C^m$ for $|z|\le2$ by the derivative bound on that
disk. Subtraction from the Cauchy formula on the half-radius disks
gives the local error bound below. Since $W_0(x)\ge h_T^{2m}$
on the real line, adding $K\exp(C'p)W_0$ to $J_0$ for sufficiently
large $C'$ gives a test positive on $[-1,1]$ and satisfying
\begin{align}
 |Q_{\rm test}(z)|&\le K\exp(Cp)\qquad (|z|\le2),\nonumber\\
 |Q_{\rm test}(\ii h_T+u)-F_+(\ii h_T+u)|
   &\le K\exp(Cp)|u|^m\qquad (|u|\le b)
 \label{eq:app-test}
\end{align}
for fixed sufficiently small $b>0$. All constants are independent
of the degree, with $m=3p$.

\subsection{A polynomial test on a fixed annulus}\label{sec:annulus}

In the next two lemmas all polynomials, the indices $M,n$ and the
variables $x,z$ are local. The integer $p=s+1$ is the scale, so $p\ge1$ and $\tau=p/T\to0$.
We will use a large \emph{fixed} radius $R$. Constants $C$ in the
proof may increase from line to line. Unless a dependence on $R$ is
indicated, the estimates hold independently of $R$ once $R\ge2$ and
$\sqrt\tau R^3\le1$. The threshold for $\tau$ can be further decreased
once $R$ has been chosen.

For a positive integer $n$ set
\[
 \mathcal A=\{z:1\le |z|\le2\},\quad
 \phi(z)=160(|z|-3/2)^2,\quad
 \|H\|^2=\int_{\mathcal A}|H(z)|^2\e^{-2n\phi(z)}\,\dd A(z),
\]
where $\dd A$ is area measure.

\begin{lemma}\label{le:productbound}
Let $H(z)=P_1(z)P_2(z)/(z-\sigma)^n$, where
$\deg P_1+\deg P_2\le2n$ and $|\sigma|\le1/10$. Then
\[
 \left\|\frac{P_1'P_2}{(z-\sigma)^n}\right\|
 +\left\|\frac{P_1P_2'}{(z-\sigma)^n}\right\|
 \le C n\|H\|.
\]
\end{lemma}
\begin{proof}
Assume $P_1P_2=c\prod_j(z-\lambda_j)\ne0$, with repeated roots
listed repeatedly. Set $A_0=|c|\prod_j(1+|\lambda_j|)$,
$F(z)=|H(z)|\e^{-n\phi(z)}$ and $B=\max_{\mathcal A}F$.
At radius $3/2$ the mean logarithm of each numerator factor is
$\log\max(3/2,|\lambda_j|)$, and that of the denominator is
$n\log(3/2)$. Hence $B\ge A_0\e^{-2n}$.
On the whole annulus, $|H|$ and each of the two absolute values
on the left before weighting are bounded by $A_0\e^{2n}$
and $2nA_0\e^{2n}$ respectively. Expand a derivative as a sum of
products with one factor deleted, using
$|z-\lambda_j|\le 2(1+|\lambda_j|)$ and $|z-\sigma|\ge.9$.
Thus a maximizer of $F$ lies in $5/4<|z|<7/4$. Outside this middle
annulus the two weighted derivatives are bounded by $C\sqrt n B$.

In the middle annulus and for $|u|\le1/8$ we have
$\phi(z+u)=\phi(z)+\Re(\beta_z u)+O(|u|^2)$ uniformly.
Apply the disk submean inequality at a maximizer to
$H(z+u)\exp(-n\phi(z)-n\beta_z u)$ with radius
$r_0=1/(16\sqrt n)$. This gives
\[
 B\le C\sqrt n\,\|H\|.
\]
Now fix any $z$ in the middle annulus with $F(z)>0$ and write
$D=\log(B/F(z))$, $d_j=|z-\lambda_j|$. Jensen's formula on disks
about $z$ gives
\[
 \sum_{d_j<r}\log(r/d_j)\le D+Cnr^2 \qquad(0<r\le1/8).
\]
Indeed there are no poles there, the circle mean of the linear
part of $\phi$ vanishes and $F\le B$. In particular
$\#\{j:d_j\le r\}\le C(D+nr^2)$ for $0<r\le1/16$ by doubling $r$.

For $d_j<r_0/2$ the numbers $r_0/d_j$ exceed two, so their sum
is at most their product if there is at least one. The first
Jensen bound gives
\[
 \sum_{d_j<r_0/2}\frac1{d_j}\le C\sqrt n\,\e^D .
\]
For the other terms the counting bound and integration give
\[
 \sum_{d_j\ge r_0/2}\frac1{d_j}
 \le Cn+\int_{r_0/2}^{1/16} C(D+nr^2)\,\frac{\dd r}{r^2}
 \le C(n+\sqrt n D).
\]
Multiplying by $F(z)$ bounds each weighted derivative by
$Cn F(z)+C\sqrt n B$. This extends to the zeros by continuity.
Integration and the submean bound finish the proof.
\end{proof}

\begin{lemma}\label{le:laurent}
Fix positive constants $c_1,c_2,C$. There are $R\ge2$ and
$\tau_0>0$, depending only on these constants, with the following
property for every integer $p\ge1$ and $0<\tau\le\tau_0$.
Let $w:\R\to\C$ be measurable with $|w(x)|\le C\exp(-c_1p x^2)$.
On $[-8R,8R]$ assume $w=\exp W$, where $W$ is analytic on the
complex disk $|x|\le8R$, $W(0)=0$ and throughout that disk
\[
 |W'(x)/p+\alpha x|\le C\sqrt\tau |x|^2,\qquad
 0<c_2\le\alpha\le C,\quad \alpha\in\R.
\]
The weight can be zero outside a real interval containing this
disk's real diameter. For a normalized polynomial of degree at most
$2p$ put
\[
 Q(x)=\prod_\lambda\frac{x-\lambda}{1+|\lambda|},\qquad
 g(x)=Q(x-\delta)Q(x+\delta),\qquad
 0\le\delta\le\sqrt\tau/(2p).
\]
If $q$ counts the roots of $Q$
in $|x|\le4R$ with multiplicity, there is a complex polynomial $P$
of degree at most $q$ with coefficients bounded by $\exp(C_R p)$ and
\begin{equation}\label{eq:laurenttest}
 \Re\int_{\R}w(x)g(x)P(x)\,\dd x\ge\exp(-C_Rp).
\end{equation}
\end{lemma}

\begin{proof}
Write $Q=Q_a Q_f$ where $Q_a$ contains all $q$ roots in the indicated
disk and $Q_f$ the remaining roots, retaining the displayed
normalization in each factor. Put $M=40p$, $n=M+2$. Use the norm
$\|H\|_R=\|H(R\,\cdot)\|$ of Lemma~\ref{le:productbound}.
For suitable analytic $A$ define
\[
 \mathcal L A(x)=\frac{A(x-2\delta)Q(x-3\delta)-
    A(x)Q(x+3\delta)\exp(W(x+2\delta)-W(x))}{2\delta p}.
\]
At zero shift the continuous limit is
$-(A'Q+3AQ'+AQW')/p$.
After multiplication by $wg$, the first numerator term at
$x=y+2\delta$ equals the second at $y$. Both are
$A(y)Q(y-\delta)Q(y+\delta)Q(y+3\delta)w(y+2\delta)$.
At zero shift the corresponding identity is
$wg\mathcal L A=-(AQ^3w)'/p$.

\paragraph{A block of Taylor coefficients.}
For $U(x)=\sum_{j=0}^M u_j(x/R)^j$, let $\mathcal T$ map its
coefficient vector to the coefficients of $\mathcal L(U/Q_f)$
on powers $(x/R)^k$ for $q+1\le k\le M+1$.
Both coefficient spaces have ordinary Euclidean norm.
We show that $\mathcal T$ has a right inverse of norm at most
$\exp(Cn)$, with $C$ independent of the chosen large radius.

For a test vector $y=(y_{q+1},\ldots,y_{M+1})$ set
\[
 f(x)=\frac1R\sum_{k=q+1}^{M+1}\bar y_k(x/R)^{-k-1}.
\]
Then $\sum_k\bar y_k(\mathcal T u)_k$ equals the integral of
$f\mathcal L(U/Q_f)$ on $|x|=3R/2$ divided by $2\pi\ii$. Shift the
first term by $2\delta$ and deform back to the same circle.
The poles at $0$ or $-2\delta$ stay inside, and $Q_f$ has no root
in the region of deformation. This gives the integral of $U D_f$
instead, where
\[
 D_f(x)=\frac{f(x+2\delta)Q(x-\delta)
 -f(x)Q(x+3\delta)\exp(W(x+2\delta)-W(x))}
 {2\delta p Q_f(x)}.
\]
At $\delta=0$ use the continuous limit, equivalently integration by parts.

\paragraph{The adjoint estimate.}
Write $H_0=f Q_a$. For real $a,b$ with $|a|,|b|\le3$, take
$H_v(x)=f(x+av)Q_a(x+bv)$ for $0\le v\le\delta$. In the
scaled coordinate $z=x/R$, the product has a denominator proportional
to $(z+av/R)^n$ and numerator of degree at most $2n$.
Lemma~\ref{le:productbound} applied to the two numerator factors,
and the direct bound $n/|x+av|\le 2n/R$ for the logarithmic
derivative of the denominator, give
\[
 \|\partial_v H_v\|_R\le C(n/R)\|H_v\|_R.
\]
Integration and Gronwall's inequality yield
\[
 \|H_\delta-H_0\|_R
 \le (\exp(Cn\delta/R)-1)\|H_0\|_R
 \le C(p\delta/R)\|H_0\|_R
\]
since $n\le42p$. On $R\le|x|\le2R$ the far factors satisfy
$Q_f(x+b\delta)/Q_f(x)=1+O(p\delta/R)$ by their distances.
For the exponential term,
\[
 \exp(W(x+2\delta)-W(x))
 =1-2\delta p\alpha x
   +O\big(\delta p\sqrt\tau R^2\big).
\]
Indeed the derivative error contributes $O(\delta p\sqrt\tau R^2)$,
the quadratic evaluation error is $O(p\delta^2)$ and the
exponential remainder is $O((\delta p R)^2)$. All are absorbed
by the displayed error since $\delta p\le\sqrt\tau/2$.
Applying the three bounds to the expression for $D_f$ proves
\[
 \|D_f-\alpha xH_0\|_R
 \le C(1/R+\sqrt\tau R^2)\|H_0\|_R
 \le C(1/R^2+\sqrt\tau R)\|xH_0\|_R.
\]
It also holds at zero shift by continuity. Choose $R$ sufficiently
large and then $\tau$ sufficiently small so that the last factor
including $C$ is at most $c_2/2$.

The Laurent powers of $xH_0$ are all between $-M-1$ and $-1$.
Let $\Pi$ be the projection to those powers. It is orthogonal in
the radial norm, so $\|\Pi D_f\|_R\ge(c_2/2)\|xH_0\|_R$.
If $D_f(Rz)=\sum_j d_j z^j$ on the annulus, coefficient pairing
in the contour integral above gives
\[
 \|\mathcal T^* y\|_2
 =R\Big(\sum_{j=0}^M |d_{-j-1}|^2\Big)^{1/2}
 \ \ge\ \frac R{\sqrt{3\pi}}\|\Pi D_f\|_R
\]
because the retained powers have modulus at most one there.

To bound $\|xH_0\|_R$ from below, write
\[
 (xH_0)(Rz)=z^{1-n}Y(z)Q_a(Rz),\qquad
 Y(z)=\sum_{k=q+1}^{M+1}\bar y_k z^{n-k-1}.
\]
On each circle $1.45\le |z|\le1.55$, the log mean of
$|Y|$ is at least $\log\|y\|_2-n\log2$ for $y\ne0$.
Indeed the coefficient norm is bounded by the leading coefficient
in modulus times the product of $1+|\lambda|$ over the roots
of $Y$, and each such factor is at most twice
$\max(|z|,|\lambda|)$. Each normalized factor of $Q_a(Rz)$
has log mean at least $-\log2$ for the same reason. The factor
$z^{1-n}$ and the radial weight each cost only $\exp(Cn)$.
Jensen's inequality on each such circle followed by radial
integration gives
$\|xH_0\|_R\ge\exp(-Cn)\|y\|_2$.
We have proved
$\|\mathcal T^*y\|_2\ge\exp(-Cn)\|y\|_2$.
The finite-dimensional singular value decomposition gives the
claimed right inverse.

\paragraph{Approximation and integration.}
For analytic $Y$ use $Y^\#(x)=\overline{Y(\bar x)}$ and set
\[
 F=g^\#\exp((W^\#-W)/2).
\]
On the real diameter $wg F=|w||g|^2$. On $|x|\le R$,
$|F|\le\exp(Cp) R^{4p}$ because $W^\#-W=O(p\sqrt\tau R^3)$
and $|g^\#|\le(R+2)^{4p}$. By the circle coefficient bound and the
right inverse just proved, choose $U$ with
$\|u\|_2\le\exp(Cp)R^{4p}$ so that
\[
 H=F-\mathcal L(U/Q_f)
\]
has zero Taylor coefficients of degrees $q+1$ through $M+1$.
Here and in the next bounds the exponent constants are still
independent of $R$.

We have $\sup_{|x|\le R}|H(x)|\le \exp(Cp)R^{6p+1}$.
Indeed on $|x|\le2R$ we have
$|U/Q_f|\le\exp(Cp)R^{4p}$ and $|Q|\le\exp(Cp)R^{2p}$,
since each normalized far factor has modulus at least $1/3$
and $2^M=\exp(O(p))$. Cauchy estimates on $|x|\le3R/2$
give the corresponding derivative bounds divided by $R$, up
to constants. Expanding the two finite differences to first order
in the sense of the mean value bound, and using
$|\exp(W(x+2\delta)-W(x))-1|\le C\delta p R$, yields
the asserted bound uniformly even as $\delta\to0$.

Take $P$ to be the Taylor polynomial of $H$ through degree $q$.
Its coefficients satisfy the required estimate. For $Y_0=R^{1/4}$
and $|x|\le Y_0$ the remainder is bounded by
\[
 2\exp(Cp) R^{6p+1}(Y_0/R)^{M+2}\le 2\exp(Cp)R^{-24p}.
\]
The integral of $|w||g|^2$ on $[-Y_0,Y_0]$ is at least
$\exp(-C_0p)$ with $C_0$ independent of $R$. Indeed apply Jensen
on $[-1,1]$, where $\Re W\ge-Cp$ and every normalized shifted root
factor has average log modulus at least $-C$. The latter follows
by integrability of the negative logarithm for bounded roots and
a uniform ratio bound for large roots. Meanwhile the integrated
Taylor error is at most $\exp(Cp)R^{-24p}$, using
$|g|\le(2+|x|)^{4p}$ and Gaussian decay.

On $[-Y_0,Y_0]$ the integral of $wg\mathcal L(U/Q_f)$ has
modulus at most
\[
 \exp(Cp)R^{Cp}\exp(-c_3p\sqrt R)
\]
for a fixed $c_3>0$. In the shift identity the two endpoint
intervals have lengths $2\delta$, cancelling the factor $1/(2\delta)$.
The three factors $Q$, the factor $U/Q_f$ and the weight on these
intervals obey the preceding polynomial and Gaussian bounds.
At $\delta=0$ use the integrated derivative identity instead.
The tail of $wgP$ outside $[-Y_0,Y_0]$ satisfies the same estimate
with possibly smaller $c_3$, by reserving half the Gaussian for
the tail and using $q\le2p$ in the coefficient bound for $P$.
All three error bounds together are below $\exp(-C_0p)/2$
after increasing the fixed $R$ and decreasing the threshold on
$\tau$ accordingly. This proves~\eqref{eq:laurenttest}.
\end{proof}

\subsection{Cancelling moments on both grids}
\label{sec:app-primal}

We apply Lemma~\ref{le:laurent} with a single fixed $R$ sufficiently
large for the primal and dual weights. Constants below may depend
on that radius. Use the exact bare saddle $h_T$ of the first
construction grid as the common height and let $B,\alpha$ be from
that grid in Section~\ref{sec:app-contour}. Use $x=u/\sqrt\tau$
and $\delta_1=\sqrt\tau/(2p)$, so $\sqrt\tau\,\delta_1=1/(2T)$.
Choose $b>0$ inside a fixed smaller analytic disk of the normalized
quotient and with $b<h_T/2$, reducing it at the outset to satisfy
all local estimates below.

For $s\ge1$ let $P_s$ be a variable monic complex polynomial
of degree $s$, with roots $\lambda$ counted with multiplicity.
For $0\le\theta\le1$ put
\[
 Q_\theta(x)=P_s(x)\prod_\lambda
 \left(1+\frac{\theta\sqrt\tau}{2\ii h_T}(x-\bar\lambda)\right),
 \qquad \delta=\theta\delta_1 .
\]
On $|x|\le b/\sqrt\tau$ take
\[
 w_\theta(x)=\exp\left(-(1-\theta)p\alpha x^2/2+
                   \theta\log B(\sqrt\tau x)\right).
\]
On the rest of the real line use
$(1-\theta)\exp(-p\alpha x^2/2)$. These weights obey the
lemma uniformly, since $8R\sqrt\tau<b$ eventually and the local
logarithmic derivative divided by $p$ is
$-\alpha x+O(\sqrt\tau |x|^2)$.
Consider the $s$ complex moments
\[
 \int_{\R}x^j w_\theta(x)Q_\theta(x-\delta)Q_\theta(x+\delta)
         \,\dd x,\qquad 0\le j<s .
\]
They depend continuously on the $s$ complex lower coefficients of
$P_s$ and on $\theta$ by symmetric polynomial dependence and
Gaussian domination at fixed $s,T$.

Take the bounded open coefficient domain on which all roots of
$P_s$ have modulus less than $6R$. Its boundary has maximum root
modulus $6R$. At $\theta>0$ each additional root has modulus
at least $2h_T/\sqrt\tau-6R>4R$. At boundary points $Q_\theta$
therefore has at most $s-1$ roots in $|x|\le4R$.
The moments cannot all vanish on the boundary by
Lemma~\ref{le:laurent}, since scalar normalization does not affect
simultaneous vanishing.

At $\theta=0$ the moment map $F$ on the $s$ complex lower
coefficients is quadratic and holomorphic. Its leading homogeneous
part $F_2$ has no nonzero common zero. Indeed such a zero would
give a nonzero polynomial of degree at most $s-1$ whose square
has all $s$ Gaussian moments zero, contrary to
Lemma~\ref{le:laurent} after normalization.

For completeness $F_2$ has real Brouwer degree $2^s$ on the unit
ball. Write $Z(z)=(z_1^2,\ldots,z_s^2)$ and consider the pencil
$(1-\lambda)F_2+\lambda Z$ with $\lambda\in\C$.
Multiply its $s$ components by all monomials of degree $s-1$
and write the products in the monomial basis of degree $s+1$.
At $\lambda=1$ they span that space, since each monomial of degree
$s+1$ in $s$ variables contains a square. A maximal minor witnessing
this is a polynomial in $\lambda$ nonzero at $1$. Whenever it is
nonzero the components have no common nonzero zero.
Join $0$ to $1$ in the complex plane avoiding the finitely many
zeros of the minor, apart from $0$ itself if necessary.
The initial map is already nonvanishing on the sphere. Thus the
degree equals that of $Z$, which is $2^s$ by counting preimages
of a sufficiently small regular value with all coordinates nonzero.

On a large sphere $F_2$ dominates $F-F_2$, since its norm has
positive minimum on the unit sphere. Hence $F$ also has degree
$2^s$ on a sufficiently large ball. Every zero lies in the chosen
coefficient domain, because even one root of modulus greater than
$4R$ would contradict Lemma~\ref{le:laurent}. By excision its degree
there is still $2^s$. Homotopy invariance now supplies a zero at
$\theta=1$.

For this zero choose the real monic $V$ of degree $2s$ with roots
$\ii h_T+\sqrt\tau\lambda$ and their conjugates. Their imaginary
parts have modulus at least $h_T-6R\sqrt\tau$, bounded away from
zero. We have
\[
 V(\ii h_T+\sqrt\tau x)=(2\ii h_T)^s\tau^{s/2}Q_1(x).
\]
Consequently the first $s$ moments of
$B(u)G(\ii h_T+u)$ vanish on $[-b,b]$. On that interval
\[
 |G(\ii h_T+\sqrt\tau x)|\le
    \tau^s\exp(Cp)(1+|x|)^{2s}
\]
since the upper roots are within $6R\sqrt\tau$ of the center
and the lower roots are bounded. On the whole real line
$V>0$, $G\ge\exp(-Cp)$ and throughout the rectangle
$|G|\le\exp(Cp)$. For $s=0$ take $V=1$ directly. The moment
requirements are then empty and all these bounds hold.

Expand the normalized bare quotient from
Section~\ref{sec:app-contour} times the ordinary Cauchy kernel
through degree $s-1$ in $u$, using quotient one on the first
grid. The error is at most $C^s C' |u|^s$ for $|u|\le b$ by
Cauchy estimates on a fixed larger disk, uniformly in the real
argument of that kernel. At $s=0$ use just the bounded kernel and
quotient. Since the integrals of the Taylor terms vanish, both grids
satisfy
\[
 |I_T(x_0)|\le K_T:=T^{-1/2}\exp(T\xi(c_L)+Cp)\tau^{3s/2}
 \qquad(x_0\in\R\text{ off the nodes}).
\]
Indeed $\sqrt{\tau/p}=T^{-1/2}$ and
$(1+|x|)^{2s}|x|^s\exp(-c_1p x^2/2)\le\exp(Cp)$ in the scaled
integral. The horizontal tails and vertical sides are exponentially
negligible since $p+s\log(1/\tau)+\log T=o(T)$, even allowing
the $O(T^2)$ kernel cost on the vertical sides. The sign test and
\eqref{eq:app-real} thus prove existence near $c_*$ when
\begin{equation}\label{eq:app-success}
 T g_0(c_L)+\tfrac12\log T+\tfrac32 s\log(1/\tau)\ge C p
\end{equation}
for a sufficiently large constant. These choices have $d>t$
eventually, so both sets of phases give a code.

\subsection{A matching test for every multiplier}

In the obstruction assume $L<T-1$ and $c=c_L-m/T\ge c_*$
with $m=3p$. Use the exact height $h_T$ for this grid in
Section~\ref{sec:app-contour}. Apply Lemma~\ref{le:laurent} with
$w(x)=B(\sqrt\tau x)$ on $|x|\le b/\sqrt\tau$ and zero elsewhere.
Normalize the largest absolute coefficient of the real polynomial
$V$ to one by positive rescaling and write
\[
 V(\ii h_T+\sqrt\tau x)=D Q(x)
\]
with $Q$ normalized as in the lemma.
At most $s$ of its roots have modulus at most $4R$ because these
correspond to roots of $V$ in the open upper half-plane.
Moreover $D$ is real and $|D|\ge\exp(-Cp)\tau^{s/2}$.
Indeed for $V(z)=v_0\prod_\rho(z-\rho)$ we have
\[
 D=v_0\prod_\rho(\sqrt\tau+|\rho-\ii h_T|),\qquad
 |v_0|\prod_\rho(1+|\rho|)\ge1 .
\]
After division by $1+|\rho|$ each factor in the first product is
bounded below by a positive constant for roots in the closed lower
half-plane and by a constant times $\sqrt\tau$ otherwise.

For the polynomial $P$ of Lemma~\ref{le:laurent}, using
$\delta=\delta_1$, put $F_+(z)=P((z-\ii h_T)/\sqrt\tau)$.
On any fixed disk this is bounded by $\tau^{-s/2}\exp(Cp)$
since $\deg P\le s$. Use~\eqref{eq:app-test} for this $F_+$.
The real polynomial $Q_{\rm test}$ of degree at most $2m$ is
positive on $[-1,1]$. Its rectangle bound is
$\tau^{-s/2}\exp(Cp)$ and the local approximation error is at
most this quantity times $|u|^m$. Thus the error in the scaled
integral~\eqref{eq:laurenttest} from replacing $P(x)$ by
$Q_{\rm test}(\ii h_T+\sqrt\tau x)$ is at most
\[
 \exp(Cp)\tau^{(m-s)/2}
 \int_{\R}|x|^m(2+|x|)^{4s}\exp(-c_1p x^2)\,\dd x
 \le \exp(C'p)\tau^{p+1/2}.
\]
Here $m=3p$ and $s=p-1$. The last expression is
$o(\exp(-C''p))$ for every fixed $C''$ as $\tau\to0$.
On the whole rectangle $|G|\le\exp(Cp)$ by coefficient
normalization. The remaining horizontal and vertical terms
have a fixed exponential loss against factors of size
$\exp(O(p+s\log(1/\tau)+\log T))=\exp(o(T))$.

Since $G(\ii h_T+\sqrt\tau x)=D^2 Q(x-\delta_1)Q(x+\delta_1)$,
the upper-side integral in increasing direction has the factor
$\sqrt\tau D^2 R_{\rm b}(\ii h_T)$ multiplying the scaled integral.
Orientation, conjugation and~\eqref{eq:laurenttest} therefore give
\[
 \frac1{2\pi\ii}\oint_\Gamma R_{\rm b}GQ_{\rm test}\,\dd z
 \le -T^{-1/2}\exp(T\xi-Cp)\tau^s ,
\]
using $R_{\rm b}(\ii h_T)\in\ii\R_{>0}$ and
$\sqrt\tau\ge T^{-1/2}$. For local $c$ the absolute auxiliary
residue sum is at most
$\exp(T\lambda(c)+Cp)\tau^{-s/2}$ by~\eqref{eq:app-dualreal}.
Replacing $c$ by $c_L$ in the two local rates costs $O(p)$ in
the exponents. We obtain a contradiction to~\eqref{eq:app-dual}
when
\begin{equation}\label{eq:app-failure}
 T g_0(c_L)+\tfrac12\log T+\tfrac32s\log(1/\tau)\le -Cp
\end{equation}
for a sufficiently large constant. Above the local range the
auxiliary sum is at most
$\exp(T\xi-c_0T+Cp)\tau^{-s/2}$, so the same contradiction holds
throughout that range.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:app-uniform}]
Along the given sequence put
\[
 A=\tfrac12\log T+\tfrac32s\log(1/\tau).
\]
Then $A/p\to\infty$ even if $s=0$ infinitely often.
Also $A=O(p\log(1/\tau))=o(T)$ since
$\log T\le p\log(T/p)$ eventually. At integers obtained by rounding
$c_*T+A/\eta\pm C'p$ for fixed $C'>0$ the quadratic error in
the Taylor expansion of $Tg_0(c_L)$ is
\[
 O(T(c_L-c_*)^2)=O(p\tau\log^2(1/\tau))=o(p).
\]
Since $g_0(c_*)=0$ and $g_0'(c_*)=-\eta$, for large enough $C'$
the lower choice satisfies~\eqref{eq:app-success} and the upper
choice satisfies~\eqref{eq:app-failure}. At the latter $c\ge c_*$
eventually because $A/p\to\infty$. Every larger $L$ is excluded too,
by the strict decrease of $g_0$ in the smooth range, the fixed gap
above the local range, or the Vandermonde argument at $L\ge T-1$.
This proves the asserted estimate for $L_{\max}$.

Now expand $(2T+1)(2t-L_{\max})$. For $s=0$ this gives the
formula for $N_{\alt}$. For $s\ge1$ replacing
$s\log(T/(s+1))$ by $s\log(T/s)$ costs at most one before
multiplication by $O(t)$. The terms in $T\log T$ and $t\log t$
differ by $O(s\log T)$. Replacing $T\log(T/s)$ by $t\log(t/s)$
before multiplication by $s$ costs $O(s(1+\log(t/s)))$.
All these errors and the change of the leading quadratic term
are $O(ts)$, giving the second length formula.

Finally, if no positive $\epsilon_0$ allowed a uniform bound
for $0\le s\le\epsilon_0t$ and all sufficiently large $t$,
choose increasing $t_j$ and $0\le s_j\le t_j/j$ for which
the maximum of the applicable absolute remainders divided by
their respective error scales exceeds $j$. This contradicts
the sequence estimates just proved.
\end{proof}

\paragraph{Scope and assistance.}
This appendix gives an analytic argument for a restricted family
of codes. The constants implicit in the remainder and in the
small-fraction range are not made explicit. In particular the
corollary does not assert that a limit exists for a fixed positive
fraction. The disclosure in Section~\ref{sec:checks} extends to the appendix.
This argument has not been formalized in a proof assistant.

\end{document}